\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amssymb}
\usepackage{xurl}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{longtable}
\usepackage{placeins}
\usepackage{array}
\usepackage{xcolor}
\usepackage{fancyhdr}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}
\newtheorem{problem}[theorem]{Open problem}
\newtheorem*{thmA}{Theorem A}
\newtheorem*{thmB}{Theorem B}
\newtheorem*{thmC}{Theorem C}
\newtheorem*{thmD}{Theorem D}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb{Z}}
\newif\ifprivate\privatefalse
\ifprivate\newcommand{\drafthead}{\small Private draft, not for circulation}\else\newcommand{\drafthead}{}\fi
\fancypagestyle{plain}{\fancyhf{}\fancyhead[C]{\drafthead}\fancyfoot[C]{\thepage}}
\fancypagestyle{firstpage}{\fancyhf{}\fancyhead[C]{\drafthead}\fancyfoot[C]{\thepage}}
\hypersetup{pdftitle={Shuffling into Oddtown: Prime-singular families of permutations and cosets of Sylow subgroups},pdfauthor={Kevin Buehler, supported by AI}}
\title[Shuffling into Oddtown]{Shuffling into Oddtown\\[4pt]
\normalfont\normalsize Prime-singular families of permutations and cosets of Sylow subgroups}
\date{\ifprivate Draft v10 r30, 26 December 2026\else 26 December 2026\fi}
\author{Kevin Buehler, supported by AI}
\begin{document}
\sloppy

\begin{abstract}
Call a family of permutations in $S_n$ $p$-singular if any two distinct members differ by an element of order
divisible by the prime $p$. A Sylow $p$-subgroup $P$ is such a family, and it is inclusion-maximal exactly
when no coset $gP$ is bad, that is, consists entirely of elements of order divisible by $p$. For $p=2$
there is no bad coset in any $S_n$ or $A_n$. Every odd prime behaves differently: there are bad cosets
inside $A_n$ for infinitely many $n$, among them $n=p^2-1$ and $n=p^2-(p-1)/2$, and the least such degree
is at most $p^2/3+O(p)$. By exhaustive computer search the least such degree is $8$ for $p=3$, $18$ for
$p=5$, $16$ for $p=7$ and $24$ for $p=11$. Below $2p$ the question reduces to one about translates of a weighted
permutation of $\Z_p$, which we settle for total weight at most $p+3$ and for affine permutations. A bad
coset doubles a Sylow family.
We then ask how large a $p$-singular family in $S_n$ can be; write $M_p(n)$ for the largest size. As in
the Oddtown theorem, a rank argument gives $M_p(n)\le\binom{2n-2}{n-1}$. For $p=3$ a Sylow subgroup is a largest family exactly when $n\le4$: an elementary
bound settles $n\le4$, and explicit families, among them one of size $90$ in $S_9$, beat it for every $n\ge5$. Computations
give exact values for small $n$, among them $M_3(7)=18$ and $M_5(9)=16$, and $24\le M_3(8)\le72$.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Background}
Let $p$ be a prime. Following Lindzey \cite{L}, a family $F\subseteq S_n$ is \emph{$p$-singular} if
$x^{-1}y$ has order divisible by $p$ for all distinct $x,y\in F$. Write $M_p(n)$ for the largest size of
a $p$-singular family in $S_n$. For $p=2$ these are the even-cycle-intersecting families. Lindzey
proved $M_2(n)\le 2^{n-1}$ with equality when $n$ is a power of two, attained by the Sylow
$2$-subgroups; the companion paper \cite{B11} halves the bound for every $n\ge3$ that is not a power of
two. For odd primes Lindzey remarks that Sylow $p$-subgroups are not always maximum $p$-singular
families and that it is unclear what the right bound should be \cite{L}. Two properties should be kept
apart here. A Sylow $p$-subgroup can fail to be \emph{maximum}, that is, some $p$-singular family is
larger; this first happens for $p=3$ at $n=5$, where $M_3(5)=5>3$, and for $p=5$ at $n=6$, where
$M_5(6)=9>5$ (Section~\ref{sec:sizes}). It can also
fail to be \emph{inclusion-maximal}, that is, some permutation can be added to it; this is the stronger
failure, and it is the subject of this paper.

A shuffle of a deck of cards is a permutation. In the companion paper \cite{B11} the quotient of two
distinct shuffles had to have even order. Here we replace $2$ by an odd prime: that is the Oddtown of our
title, after the Eventown and Oddtown theorems of extremal set theory \cite{Be,BF}. Oddtown also lends us
its proof, by a matrix with non-zero diagonal and zeros elsewhere (Section~\ref{sec:sizes}).

A Sylow $p$-subgroup $P$ is always $p$-singular, since two distinct elements differ by a non-trivial
$p$-element. It can be enlarged by one permutation $g$ exactly when every element of $g^{-1}P$ has
order divisible by $p$ (Proposition~\ref{prop:max}). This leads to the question of this paper.

\begin{definition}
Let $P$ be a Sylow $p$-subgroup of $S_n$. A coset $gP$ is \emph{bad} if it contains no $p$-regular
element, that is, if every element of $gP$ has a cycle of length divisible by $p$. There is a \emph{bad coset at
$n$} (for $p$) if some coset of a Sylow $p$-subgroup of $S_n$ is bad.
\end{definition}

For finite groups in general such cosets exist: answering a question of Paige, Thompson~\cite{T}
showed that in $\mathrm{SL}(2,53)$ some coset of a Sylow $2$-subgroup contains only elements of even
order; Goldstein and Guralnick \cite[Theorem~1.1]{GG} state this for $\mathrm{PSL}(2,53)$, and they show
that for every odd prime $p$ infinitely many finite simple groups have a coset of a Sylow
$p$-subgroup without $p$-regular elements \cite[abstract and Theorem~1.2]{GG}. For symmetric groups and $p=2$
there is none: every coset of a Sylow $2$-subgroup of $S_n$ contains an element of odd order
\cite[Theorem~21]{B11}; so there is none in $A_n$ either, since for $g\in A_n$ such an element of $gP$ is even and lies in
$g(P\cap A_n)$.

Two results in the literature rule out special kinds of bad cosets in alternating and symmetric
groups. Kundu and Mishra \cite[Proposition~3.5]{KM} show that for $p\ge3$ and $p\le n\le2p-1$ no
non-trivial coset of a Sylow $p$-subgroup of $A_n$ consists entirely of $p$-cycles. Zhang and Shen
\cite[Theorem~1.1]{ZS} show that if $G$ is an alternating or symmetric group, $P$ a Sylow
$p$-subgroup and a coset $P\alpha$ contains only elements whose orders are powers of $p$, then
$\alpha\in P$. The bad cosets of this paper satisfy the weaker condition that every order is divisible
by $p$, and their elements can have mixed orders: in the coset at $p=5$, $n=18$ of
Remark~\ref{rem:small} the members have orders $60$, $40$ and $15$. The existence of bad cosets in
finite groups is due to Thompson and to Goldstein and Guralnick, as above. What this paper adds for
symmetric and alternating groups is a list of explicit degrees with bad cosets inside $A_n$, the least
such degree for $p\le11$, and the reduction of the range $p\le n<2p$ to a question about weighted
return maps on $\Z_p$, together with upper and lower bounds for $M_p(n)$.

\emph{Relation to the companion paper.} For $p=2$ the companion paper \cite{B11} shows that Sylow
$2$-subgroups of $S_n$ are inclusion-maximal \cite[Corollary~22]{B11}; for every odd prime this fails at
infinitely many degrees (Theorem~A). No lettered or numbered statement here depends on \cite{B11}.

\subsection{Results}
Throughout, $p$ is an odd prime.

\begin{thmA}[Existence]
There is a bad coset of a Sylow $p$-subgroup inside $A_n$ for
\begin{gather*}
n=p^2-1,\qquad n=p(p-1)+r\ \text{ with } \tfrac{p+1}{2}\le r\le p-1,\ r\equiv\tfrac{p+1}{2}\pmod 2,\\
n=\tfrac{p(p-1)}{2}+3\ \ (p\ge 7),\qquad n=\tfrac{p^2-(p-6)u}{2}\ \ (p\ge7),\qquad
n=\tfrac{p-1}{d}\,p+3,
\end{gather*}
where $u$ is the largest integer with $u\le(p-1)/3$ and $u\equiv1\pmod4$, and $d\ge2$ is a divisor of
$p-1$ such that some $t\in\Z_p$ lies outside the set $R(D)$ of Proposition~\ref{prop:marks}, where
$D$ is the subgroup of order $d$ of $\Z_p^*$ together with $0$ (this holds for every such $d$ with
$p>d^2+1$); and for every $n$ obtained from
one of these by adding, without carry in base $p$, any non-negative integer. In particular, the least
degree with a bad coset is at most $p^2/3+O(p)$, and for these $n$ a Sylow $p$-subgroup of $S_n$, or of
$A_n$, is not an inclusion-maximal $p$-singular family.
\end{thmA}

The cosets are explicit (Theorems~\ref{thm:refl}, \ref{thm:prim}, \ref{thm:three} and~\ref{thm:third},
Proposition~\ref{prop:marks}, Corollary~\ref{cor:inf}): in each of them every element has a cycle of
length divisible by $p$, read off from a weighted return map (Lemma~\ref{lem:chain}).

\begin{thmB}[Least degree; computer-assisted]
The least $n$ with a bad coset is $8$ for $p=3$, $18$ for $p=5$, $16$ for $p=7$ and $24$ for $p=11$.
\end{thmB}

Below $2p$ the problem becomes a question about one permutation of $\Z_p$
(Lemma~\ref{lem:range}). Let $\varphi$ be a permutation of $\Z_p$ and $w\colon\Z_p\to\{1,2,\dots\}$ a
weight. For $s\in\Z_p$ let $\sigma_s(y)=\varphi(y)+s$, and give a cycle of $\sigma_s$ the sum of the
weights of its points.

\begin{question}\label{conj:main}
If $\sum_y w(y)<2p$, is there always some $s\in\Z_p$ such that no cycle of $\sigma_s$ has weight exactly
$p$? Equivalently, is there no bad coset at any $n<2p$?
\end{question}

\begin{thmC}
The answer to Question~\ref{conj:main} is yes when $\sum_y w(y)\le p+3$, and when $\varphi$ is affine.
Hence there is no bad coset at $n$ for $p\le n\le p+3$ with $n<2p$.
\end{thmC}

The answer is also yes for $p\le 7$, by Theorem~B, and for $p=11$ and $13$, by exhaustive computation
(Proposition~\ref{prop:p1113}); these cases are computed, not proved by hand. Integrality of the
weights is needed (Remark~\ref{rem:noslack}(d)).

Section~\ref{sec:2p2} studies chain elements with two blocks at degree $2p+2$: bad ones exist for
$p=3,7,11$; among those whose return map is an affine map with two values exchanged, bad ones occur
only for $p=7$ and $11$ (with $p\ge5$); and by exhaustive computation none exist for $p=5$ and $p=13$. These statements concern chain elements only,
not all cosets at degree $2p+2$.

Section~\ref{sec:sizes} turns to the sizes $M_p(n)$. A bad coset $gP$
gives the $p$-singular family $P\cup gP$ of size $2|P|$ (Lemma~\ref{lem:double}). The upper bounds of
Propositions~\ref{prop:binom} and~\ref{prop:binomq}, $\binom{2n-2}{n-1}$ and, when a prime other than
$p$ divides $n$, $\binom{2n-4}{n-2}$, are rank bounds modelled on the Oddtown theorem of
Berlekamp~\cite{Be} and the linear algebra method of Babai and Frankl~\cite{BF}: a matrix indexed by the
family is diagonal with non-zero diagonal, yet is a sum of few matrices of rank one. For large $n$ they
are far smaller than the elementary permutation-code bound $n!/(p-1)!$. In our range smaller bounds come
from exact linear programming certificates and from computer search; for example $M_3(7)=18$,
$24\le M_3(8)\le72$, $M_5(6)=9$ with one maximum family up to equivalence, and $M_5(9)=16$
(Table~\ref{tab:values} lists all values). Two product rules give the existence
of the growth rate $c_p=\lim_n M_p(n)^{1/n}$, with $1.755<c_3\le4$. For $p=2$, Sylow subgroups attain
Lindzey's bound at every power of two \cite{L}. For $p=3$ the answer is different:

\begin{thmD}
For $p=3$ a Sylow subgroup of $S_n$ is a $3$-singular family of the largest size exactly when $n\le4$.
\end{thmD}

This is Theorem~\ref{thm:sylowbeat}; its proof rests on explicit families that can be checked pair by
pair, not on an exhaustive search.

Sections~\ref{sec:setting}, \ref{sec:degrees}, \ref{sec:least} and \ref{sec:sizes} make statements
about all cosets or all families. Sections~\ref{sec:chain}, \ref{sec:exist} and \ref{sec:2p2} are
about chain elements (Definition~\ref{def:chain}); Section~\ref{sec:below} is about pairs
$(\varphi,w)$, which by Lemma~\ref{lem:range} cover all cosets at degrees below $2p$.

\section{Setting}\label{sec:setting}
Permutations are composed from right to left: $g\circ h$, also written $gh$, applies $h$ first. An
element is \emph{$p$-regular} if its order is prime to $p$, that is, if none of its cycles has length
divisible by $p$. A coset $gP$ is bad when every member has \emph{some cycle whose length is divisible
by $p$}; the length need not be $p$ or $2p$. In the bad coset at $p=5$, $n=18$ of
Remark~\ref{rem:small}, fifty members have cycle type $(15,3)$: each is $5$-singular, its only cycle of
length divisible by $5$ has length $15$, and it is not a $5$-element.

\begin{lemma}\label{lem:inv}
\textup{(a)} Whether there is a bad coset at $n$ depends neither on the choice of $P$ nor on taking left
cosets $gP$ or right cosets $Pg$. \textup{(b)} For $h\in P$, $hgP$ is bad if and only if $gP$ is bad.
\textup{(c)} For $\nu$ in the normaliser of $P$, $(\nu g\nu^{-1})P$ is bad if and only if $gP$ is bad.
\end{lemma}

\begin{proof}
For $x\in S_n$ we have $x(gP)x^{-1}=(xgx^{-1})(xPx^{-1})$, and conjugation preserves orders. Sylow
subgroups are conjugate and $Pg=g^{-1}(gP)g$; this gives (a), and (c) is the case $xPx^{-1}=P$. For
(b), $hgx=h(gxh)h^{-1}$, and $xh$ runs over $P$ when $x$ does, so $hgP=h(gP)h^{-1}$.
\end{proof}

\begin{proposition}\label{prop:max}
A Sylow $p$-subgroup $P$ of $S_n$ is a $p$-singular family. It is inclusion-maximal among
$p$-singular families if and only if there is no bad coset at $n$.
\end{proposition}

\begin{proof}
Two distinct elements of $P$ differ by a non-trivial $p$-element. For $g\notin P$ the family
$P\cup\{g\}$ is $p$-singular if and only if every $g^{-1}h$, $h\in P$, has order divisible by $p$, that
is, if and only if $g^{-1}P$ is bad. Inversion sends $g^{-1}P$ to $Pg$, which is conjugate to $gP$;
thus either test works. A bad coset is never $P$ itself, since $1\in P$. Lemma~\ref{lem:inv}(a)
removes the dependence on $P$.
\end{proof}

\begin{lemma}[Doubling]\label{lem:double}
If $gP$ is a bad coset of a Sylow $p$-subgroup $P$ of a finite group, then $P\cup gP$ is a $p$-singular
family of size $2|P|$.
\end{lemma}

\begin{proof}
The cosets are disjoint, since $1\in P$ is $p$-regular and so $gP\ne P$. Two distinct members of one
coset differ by a non-trivial element of $P$: $(gx)^{-1}(gy)=x^{-1}y$. For $x,y\in P$ the quotient
$x^{-1}(gy)$ is conjugate to $gyx^{-1}\in gP$, so its order is divisible by $p$, and $(gy)^{-1}x$ is its
inverse.
\end{proof}

The proof uses only conjugacy invariance, inverses and the fact that the non-identity elements of $P$
have order divisible by $p$, so the lemma holds for any $p$-subgroup $P$.

The bad cosets at the least degrees of Theorem~B lie in $A_n$ (Remark~\ref{rem:small} and
Theorem~\ref{thm:refl}), so the lemma gives $p$-singular families of sizes $18$, $250$, $98$ and $242$ inside
$A_8$, $A_{18}$, $A_{16}$ and $A_{24}$ for $p=3,5,7,11$. At $p=3$ Proposition~\ref{prop:M38} gives $24$.

\subsection*{The Sylow subgroup for \texorpdfstring{$n<p^2$}{n<p\textasciicircum 2}}
Write $n=kp+r$ with $0\le r\le p-1$ and $0\le k\le p-1$. The points are $(j,x)$ with $1\le j\le k$ and
$x\in\Z_p$ (the block $B_j$), and $r$ extra points. Let $a_j$ be the $p$-cycle $(j,x)\mapsto(j,x+1)$. Then
$P=\langle a_1,\dots,a_k\rangle$ has order $p^k$, the full power of $p$ in $n!$, so it is a Sylow
$p$-subgroup of $S_n$, and of $A_n$ since $p$ is odd. It fixes the extra points. For
$h=a_1^{s_1}\cdots a_k^{s_k}$ put $s(h)=s_1+\dots+s_k\in\Z_p$.

\section{Moving between degrees}\label{sec:degrees}

\begin{lemma}[No carry]\label{lem:nocarry}
Let $n=n_1+n_2$, where adding $n_1$ and $n_2$ in base $p$ produces no carry. If there is a bad coset at
$n_1$, there is one at $n$. If the first consists of even permutations, so does the second.
\end{lemma}

\begin{proof}
By Legendre's formula the power of $p$ in $n!$ is $(n-s_p(n))/(p-1)$, where $s_p$ is the sum of the
digits in base $p$. No carry means $s_p(n)=s_p(n_1)+s_p(n_2)$, so $n!$ and $n_1!\,n_2!$ contain the same
power of $p$. Hence for Sylow subgroups $P_i$ of $S_{n_i}$ the group $P_1\times P_2\le S_{n_1}\times
S_{n_2}\le S_n$ is a Sylow $p$-subgroup of $S_n$. If $gP_1$ is bad, every member $(gh_1,h_2)$ of the coset
$(g,1)(P_1\times P_2)$ has order divisible by the order of $gh_1$, hence by $p$. The members are even when
the $gh_1$ are, since $P_2$ consists of even permutations.
\end{proof}

\begin{corollary}\label{cor:small}
\textup{(a)} There is no bad coset at $n<p$. \textup{(b)} If $p\nmid n$ and there is a bad coset at
$n-1$, there is one at $n$; equivalently, if $p\nmid n$ and there is no bad coset at $n$, there is none
at $n-1$.
\end{corollary}

\begin{proof}
(a) $P$ is trivial and no element of $S_n$ has order divisible by $p$. (b) Lemma~\ref{lem:nocarry} with
$n_2=1$: there is no carry exactly when the last digit of $n-1$ is not $p-1$.
\end{proof}

\emph{The no-carry hypothesis cannot be dropped.} A Sylow $3$-subgroup has $8!/9=4{,}480$ cosets in $S_8$ and
$9!/81=4{,}480$ cosets in $S_9$. By computation, exactly $24$ of them are bad in $S_8$ and none is bad in
$S_9$, although $9=8+1$. So a Sylow $3$-subgroup of $S_9$ is inclusion-maximal
(Proposition~\ref{prop:max}), although $M_3(9)\ge90>81$ (Proposition~\ref{prop:big}(b)). The count was
made by two programs written independently, which test every member of every coset; one of them tests
left and right cosets.

The next two reductions make the exhaustive searches of Section~\ref{sec:least} feasible.

\begin{lemma}[One extra point]\label{lem:one}
Let $n=kp+1$ with $1\le k<p$ and extra point $q$, and suppose there is no bad coset at $n-1$. Then there
is a bad coset at $n$ if and only if there is one with $g(q)=(1,0)$. Exactly $(n-1)!/p^k$ cosets $gP$ have
$g(q)=(1,0)$.
\end{lemma}

\begin{proof}
$P$ fixes $q$, so $g(q)$ is the same for all members of $gP$; this gives the count. If $g(q)=q$, the
members of $gP$ fix $q$ and restrict to a coset of $P$ in the symmetric group on the $kp$ block points,
with the same orders: not bad, by assumption. Otherwise $g(q)$ is a block point. Conjugation by a
permutation of the blocks, which normalises $P$ and fixes $q$, moves it into $B_1$
(Lemma~\ref{lem:inv}(c)), and left multiplication by a power of $a_1$ moves it to $(1,0)$
(Lemma~\ref{lem:inv}(b)).
\end{proof}

\begin{proposition}[Two extra points]\label{prop:two}
Let $n=kp+2$ with $2\le k<p$ and extra points $q_0,q_1$, and suppose there is no bad coset at $n-1$ nor
at $n-2$. Then there is a bad coset at $n$ if and only if there is one with
\[
(g(q_0),g(q_1))\in\bigl\{\,((1,0),(1,1)),\ ((1,0),(2,0)),\ ((1,0),q_0)\,\bigr\}.
\]
Each of the three cases contains exactly $(n-2)!/p^k$ cosets.
\end{proposition}

\begin{proof}
The pair $(u,v)=(g(q_0),g(q_1))$ depends only on the coset. Under $g\mapsto hg$, $h\in P$, it becomes
$(h(u),h(v))$; under $g\mapsto\nu g\nu^{-1}$ with $\nu$ in the normaliser fixing $q_0,q_1$ it becomes
$(\nu(u),\nu(v))$; under conjugation by $\tau=(q_0\,q_1)$, which commutes with $P$, it becomes
$(\tau(v),\tau(u))$. All three preserve badness (Lemma~\ref{lem:inv}).

\emph{Reducible pairs.} If $u=q_0$ or $v=q_1$, every member fixes an extra point and the coset restricts
to a coset at $n-1$ with the same orders. If $(u,v)=(q_1,q_0)$, every member contains the transposition
$(q_0\,q_1)$; the coset restricts to a coset at $n-2$, and since $p$ is odd divisibility of orders by $p$
is unchanged. Neither is bad, by assumption.

\emph{The other pairs.} If $u=q_1$, then $v$ is a block point and conjugation by $\tau$ gives the pair
$(v,q_0)$. So we may take $u$ in a block; a block permutation and a power of $a_1$ move $u$ to $(1,0)$
without moving an extra point. If now $v=q_0$ we are in the third case. If $v=(1,x)$ with $x\neq0$, the
map $(1,y)\mapsto(1,x^{-1}y)$, identity elsewhere, normalises $P$, fixes $(1,0)$ and moves $v$ to
$(1,1)$. If $v\in B_j$ with $j\ge2$, a block permutation fixing $B_1$ pointwise moves $B_j$ to $B_2$, and a
power of $a_2$ moves $v$ to $(2,0)$.

\emph{Count.} Exactly $(n-2)!$ permutations have a given pair, and the $p^k$ members of a coset share it.
\end{proof}

\section{Chain elements and the return map}\label{sec:chain}
The statements of this section are about chain elements, except Lemma~\ref{lem:range}, which covers all
cosets at degrees $p\le n<2p$.

\begin{definition}\label{def:chain}
Let $n=kp+r$ with $1\le k\le p-1$ and $0\le r\le p-1$. Let $\varphi$ be a permutation of $\Z_p$ and
$e\colon\Z_p\to\{0,1,2,\dots\}$ with $\sum_y e(y)=r$. The \emph{chain element} $g=g(\varphi,e)$ sends
$(j,x)\mapsto(j+1,x)$ for $j<k$, and sends $(k,y)$ through $e(y)$ extra points to $(1,\varphi(y))$;
each extra point lies on exactly one of these paths. The \emph{weight} of $y$ is $w(y)=k+e(y)$, and
$\sigma_s(y)=\varphi(y)+s$ for $s\in\Z_p$.
\end{definition}

\begin{lemma}[Chain lemma]\label{lem:chain}
Let $g=g(\varphi,e)$ and $h\in P$ with $s=s(h)$. The cycles of $g\circ h$ correspond to the cycles $C$ of
$\sigma_s$, and the cycle belonging to $C$ has length $\sum_{y\in C}w(y)$. So $gP$ is bad if and only if
for every $s\in\Z_p$ some cycle of $\sigma_s$ has weight divisible by $p$.
\end{lemma}

\begin{proof}
Let $h=a_1^{s_1}\cdots a_k^{s_k}$. Starting at $(1,x)$, the map $g\circ h$ visits $(2,x+s_1)$,
$(3,x+s_1+s_2)$, \dots, $(k,x+s_1+\dots+s_{k-1})$. The next step applies $h$, reaching $(k,y)$ with
$y=x+s$, and then $g$, which runs through $e(y)$ extra points (fixed by $h$) and arrives at
$(1,\varphi(y))$. So the first return to $B_1$ happens after $k+e(y)$ steps and is the map
$x\mapsto\varphi(x+s)$; in the coordinate $y=x+s$ this is $y\mapsto\varphi(y)+s=\sigma_s(y)$. Every point
lies on exactly one such path.
\end{proof}

For $k\ge2$ chain elements are special. For one block, deleting the cycles that lie entirely on extra
points reduces every coset to a chain element without changing badness (proof of Lemma~\ref{lem:range}).

\begin{lemma}[The range $p\le n<2p$]\label{lem:range}
Let $p\le n<2p$. There is a bad coset at $n$ if and only if there are a permutation $\varphi$ of $\Z_p$
and weights $w\colon\Z_p\to\{1,2,\dots\}$ with $\sum_y w(y)\le n$ such that for every $s\in\Z_p$ some
cycle of $\sigma_s$ has weight exactly $p$.
\end{lemma}

\begin{proof}
Here $k=1$, $P=\langle a\rangle$ and $r=n-p$. Let $g\in S_n$. For $y\in B_1$ let $\varphi(y)$ be the first
point of $B_1$ on the path $g(y),g^2(y),\dots$, and $e(y)$ the number of extra points passed before it.
The extra points on no such path form cycles of $g$ of length at most $r<p$; they are cycles of every
member $g\circ a^s$ as well and do not affect badness. On the remaining points $g$ is the chain element
$g(\varphi,e)$, of total weight $\sum w\le n<2p$. By Lemma~\ref{lem:chain} the other cycles of $g\circ
a^s$ have the weights of the cycles of $\sigma_s$, and a positive weight below $2p$ is divisible by $p$
only if it equals $p$. Conversely, a pair $(\varphi,w)$ of total weight $p+r'\le n$ gives the chain element
at $p+r'$, extended by $n-p-r'$ fixed points.
\end{proof}

So a positive answer to Question~\ref{conj:main} is equivalent to the absence of bad cosets below
$2p$ (Lemma~\ref{lem:range} and Corollary~\ref{cor:small}). Call a pair $(\varphi,w)$ with $\sum w<2p$
\emph{bad} if every $\sigma_s$ has a cycle of weight exactly $p$; the question asks whether there is
none.
Write $\sum_y w(y)=p+r$ and $e=w-1$, so $0\le r\le p-1$ and $\sum e=r$.

\section{Existence}\label{sec:exist}
In this section $g$ is a chain element and $P$ is the subgroup of Section~\ref{sec:setting}.

\begin{theorem}[Reflections]\label{thm:refl}
Let $(p+1)/2\le r\le p-1$ and let $D\subseteq\Z_p$ have $r$ elements. Let $k=p-1$, $\varphi(y)=-y$,
$e=1$ on $D$ and $e=0$ elsewhere, so $n=p(p-1)+r$. Then every element of $gP$ has a cycle of length $p$
or $2p$; in particular $gP$ is bad. The coset lies in $A_n$ if and only if $r\equiv(p+1)/2\pmod2$.
\end{theorem}

\begin{proof}
$\sigma_s(y)=s-y$ is a reflection: it fixes $y_0=s/2$ and exchanges the two points of each of the
$(p-1)/2$ pairs $\{y,s-y\}$. By Lemma~\ref{lem:chain} the cycle through $y_0$ has length $(p-1)+e(y_0)$,
which is $p$ if $y_0\in D$. If $y_0\notin D$, the $r\ge(p+1)/2$ elements of $D$ lie in $(p-1)/2$ pairs, so
some pair lies inside $D$, and its cycle has length $2(p-1)+2=2p$.

Sign: $g$ is the member with $s=0$ and has $1+(p-1)/2$ cycles, so its sign is
$(-1)^{n-1-(p-1)/2}=(-1)^{r+(p+1)/2}$, as $p(p-1)$ is even. $P$ consists of even permutations.
\end{proof}

The case $r=(p+1)/2$ gives $n=p^2-(p-1)/2$, always inside $A_n$: degrees $8$, $23$, $46$ for $p=3,5,7$.
The case $r=p-1$, $D=\Z_p\setminus\{0\}$, gives $n=p^2-1$, inside $A_n$ only for $p\equiv3\pmod4$. The
bound on $r$ is needed for this proof: with $r=(p-1)/2$ and $D=\{1,\dots,(p-1)/2\}$ the element $g$
itself has no cycle of length $p$ or $2p$, and for $p=3,5$ that coset is not bad ($6$ of $9$ and $250$
of $625$ members are $p$-regular).

\begin{theorem}[Primitive root]\label{thm:prim}
Let $a$ be a primitive root mod $p$, $k=p-1$, $\varphi(y)=ay$, $e(0)=0$ and $e(y)=1$ for $y\ne0$, so
$n=p^2-1$. Then every element $gh$, $h\in P$, of $gP$ has exactly two cycles, of lengths $p$ and $p^2-p-1$ if $s(h)\neq0$,
and $p-1$ and $p(p-1)$ if $s(h)=0$. So $gP$ is bad and lies in $A_n$.
\end{theorem}

\begin{proof}
$\sigma_s(y)=ay+s$ fixes $z=s/(1-a)$ and satisfies $\sigma_s(y)-z=a(y-z)$, so the other $p-1$ points form
one cycle. If $s\ne0$ then $z\ne0$: the fixed point gives a cycle of length $(p-1)+1=p$, and the rest has
length $n-p$. If $s=0$ then $z=0$: the lengths are $p-1$ and $(p-1)(p-1)+(p-1)=p(p-1)$. Two cycles and $n$
even give an even permutation.
\end{proof}

\begin{theorem}[Three extra points]\label{thm:three}
Let $p\ge7$, $k=(p-1)/2$, $\varphi(y)=-y$, and $e=1$ on $T=\{0,1,3\}$, $e=0$ elsewhere, so
$n=p(p-1)/2+3$. Then every element of $gP$ has a cycle of length $p$, and $gP$ lies in $A_n$.
\end{theorem}

\begin{proof}
A pair $\{y,s-y\}$ of $\sigma_s$ with exactly one point in $T$ gives a cycle of length $2k+1=p$. Such a
pair exists unless $T=s-T$. A reflection that maps a set of three points to itself fixes one of them,
so $s=2t$ with $t\in T$, that is $s\in\{0,2,6\}$, and exchanges the other two: $1+3=0$, or $0+3=2$, or
$0+1=6$ in $\Z_p$. This needs $p\mid4$, $p\mid1$ or $p\mid5$. So for $p\ge7$ no $s$ has $T=s-T$.

Sign: $g$ has the cycles of $\sigma_0$, namely the fixed point $0$ and $(p-1)/2$ pairs, so $n$ minus the
number of cycles is $p(p-1)/2+3-1-(p-1)/2=(p-1)^2/2+2$, which is even.
\end{proof}

For $p=5$ the same data ($n=13$) fail, in agreement with the later Theorem~\ref{thm:least}: $T=1-T$, and $5$ of the $25$ members are
$5$-regular.

Two variations of Theorem~\ref{thm:three} use more marks or heavier marks.

\begin{proposition}[Three marks, multiplicative return map]\label{prop:marks}
Let $p\ge5$, let $d\ge2$ divide $p-1$, $k=(p-1)/d$, let $a\in\Z_p^*$ have order $d$, $H=\langle a\rangle$ and
$D=H\cup\{0\}$, and put
\[
R(D)=\Bigl\{\tfrac{z-x}{y-x}:x,y,z\in D,\ x\ne y\Bigr\}\subseteq\Z_p .
\]
If $t\notin R(D)$, the chain element with $k$ blocks, $\varphi(y)=ay$ and $e=1$ on $T=\{0,1,t\}$, $e=0$
elsewhere, at $n=kp+3$, gives a bad coset inside $A_n$. Such a $t$ exists whenever $p>d^2+1$.
\end{proposition}

\begin{proof}
Here $n=kp+3<p^2$ and $r=3\le p-1$, so Definition~\ref{def:chain} applies, and $0,1\in R(D)$ (take $z=x$ or
$z=y$), so $t\ne0,1$. The map $\sigma_s(y)=ay+s$ fixes $b=s/(1-a)$ and satisfies $\sigma_s(y)-b=a(y-b)$, so
its other cycles are the $k$ circles $b+vH$, $v\ne0$, of $d$ points each. A circle containing exactly one
mark has weight $kd+1=p$, and by Lemma~\ref{lem:chain} the corresponding member has a cycle of length $p$.
Suppose that for some $s$ no circle contains exactly one mark. At most one mark is the fixed point $b$, so
at least two marks lie on circles, and each circle holds none or at least two of them; as there are at
most three, they all lie on one circle $b+vH$. Then $T\subseteq b+vD$: write $0=b+vx$, $1=b+vy$, $t=b+vz$
with $x,y,z\in D$ distinct. Then $t=(z-x)/(y-x)\in R(D)$, a contradiction.

Sign: the member $g$ (shift $0$) has the cycles of $\sigma_0$, namely $k+1$ of them, and
$n-(k+1)=k(p-1)+2$ is even; $P$ consists of even permutations.

Count: the ratios with $z\in\{x,y\}$ are $0$ and $1$. The ordered triples of distinct points of $D$ number
$(d+1)d(d-1)$, and multiplying all three by an element of $H$ permutes them freely without changing the
ratio. So $|R(D)|\le2+(d+1)(d-1)=d^2+1$, and some $t\in\Z_p$ lies outside $R(D)$ when $p>d^2+1$.
\end{proof}

For $d=2$ the map is the reflection $y\mapsto-y$ of Theorem~\ref{thm:three}.

\begin{theorem}[Heavy marks]\label{thm:third}
Let $p\ge7$, let $u$ be the largest integer with $u\le(p-1)/3$ and $u\equiv1\pmod4$, and let $k=(p-u)/2$.
The chain element with $k$ blocks, $\varphi(y)=-y$ and $e=u$ on $T=\{0,1,3\}$, $e=0$ elsewhere, at
\[
n=kp+3u=\frac{p^2-(p-6)u}{2},
\]
gives a bad coset inside $A_n$. Since $u\ge(p-1)/3-4$, $n=p^2/3+O(p)$.
\end{theorem}

\begin{proof}
As $p\ge7$, $u=1$ is admissible, so $u\ge1$; $u$ and $p$ are odd, so $k$ is an integer, and $1\le k\le p-1$,
$r=3u\le p-1$, so Definition~\ref{def:chain} applies. As in the proof of Theorem~\ref{thm:three}, for every
$s$ some pair $\{y,s-y\}$ of $\sigma_s$ contains exactly one mark, because no reflection maps $T$ to itself
when $p\ge7$; its weight is $2k+u=p$, and Lemma~\ref{lem:chain} gives a cycle of length $p$.

Sign: $g$ has the $(p+1)/2$ cycles of $\sigma_0$; put $N=n-(p+1)/2$, so
$2N=p^2-p-1-(p-6)u$. As $u\equiv1\pmod4$, $(p-6)u\equiv p-6\pmod 4$, so
$2N\equiv p^2-2p-3=(p-3)(p+1)\equiv0\pmod 4$, since $p-3$ and $p+1$ are even. So $N$ is even and $g$ is an
even permutation; $P$ consists of even permutations.

Size: $u>(p-1)/3-4$ by maximality, so $n=\bigl(p^2-(p-6)u\bigr)/2=p^2/2-p^2/6+O(p)=p^2/3+O(p)$.
\end{proof}

The degree $p(p-1)/2+3$ of Theorem~\ref{thm:three} is about $p^2/2$; Theorem~\ref{thm:third} lowers the
leading constant to $1/3$.

\begin{corollary}\label{cor:inf}
For every odd prime $p$ there are infinitely many $n$ with a bad coset of a Sylow $p$-subgroup inside
$A_n$, namely every $n=n_1+n_2$ without carry in base $p$ with $n_1$ one of the degrees of
Theorems~\ref{thm:refl} (with $r\equiv(p+1)/2\pmod 2$), \ref{thm:prim}, \ref{thm:three} and~\ref{thm:third}
and Proposition~\ref{prop:marks}. For such $n$
a Sylow $p$-subgroup of $S_n$, and of $A_n$, is not an inclusion-maximal $p$-singular family.
\end{corollary}

\begin{proof}
Theorems~\ref{thm:refl}, \ref{thm:prim}, \ref{thm:three} and~\ref{thm:third}, Proposition~\ref{prop:marks},
Lemma~\ref{lem:nocarry} and Proposition~\ref{prop:max}. For
$A_n$ the argument of Proposition~\ref{prop:max} applies verbatim, since a Sylow $p$-subgroup of $S_n$ is
one of $A_n$ and the cosets found lie in $A_n$.
\end{proof}

This proves Theorem~A.

\begin{remark}[Small examples]\label{rem:small}
Number the points $0,\dots,n-1$; $P$ is generated by the $p$-cycles $x\mapsto x+1$ on consecutive blocks
of $p$ points, and $g$ is given as the list $g(0),\dots,g(n-1)$; $\varphi$ is given as the list
$\varphi(0),\dots,\varphi(p-1)$. All three are chain elements and even permutations. Figure~\ref{fig:coset}
shows the members of the coset at $p=5$, $n=18$.
\begin{itemize}
\item $p=5$, $n=18$ ($k=3$, $\varphi=(0,2,1,3,4)$, $e=(0,0,0,1,2)$):
$g=5\ 6\ 7\ 8\ 9\ 10\ 11\ 12\ 13\ 14\ 0\ 2\ 1\ 15\ 16\ 3\ 17\ 4$. Cycle types of the $125$ members:
$(6,5,4,3)$ $25$ times, $(10,8)$ $50$ times, $(15,3)$ $50$ times. In the $50$ members of type $(15,3)$
the only cycle of length divisible by $5$ is a $15$-cycle: a bad coset need not have a cycle of length
$p$ or $2p$ in every member.
\item $p=7$, $n=16$ ($k=2$, $\varphi=(0,5,1,4,2,6,3)$, $e=1$ at $y=5,6$):
$g=7\ 8\ 9\ 10\ 11\ 12\ 13\ 0\ 5\ 1\ 4\ 2\ 14\ 15\ 6\ 3$. Types of the $49$ members: $(7,4,3,2)$ $14$
times, $(9,7)$ $14$ times, $(14,2)$ $21$ times.
\item $p=11$, $n=24$ ($k=2$, $\varphi=(0,1,4,7,10,2,5,8,9,3,6)$, $e=1$ at $y=9,10$):
$g=11\ 12\ \dots\ 21\ 0\ 1\ 4\ 7\ 10\ 2\ 5\ 8\ 9\ 22\ 23\ 3\ 6$. Types of the $121$ members:
$(11,6,4,3)$, $(11,9,2,2)$ and $(13,11)$ $22$ times each, $(22,2)$ $55$ times.
\end{itemize}
\end{remark}

\begin{figure}[ht]
\centering\includegraphics[width=\textwidth]{figA.png}
\caption{The $125$ members $gh$, $h\in P$, of two cosets of the Sylow $5$-subgroup $P$ of $S_{18}$,
laid out by the exponents of $h$ on the three blocks. Left: the bad coset of Remark~\ref{rem:small}; every
member is $5$-singular, of cycle type $(15,3)$, $(10,8)$ or $(6,5,4,3)$ ($50$, $50$ and $25$ members). Right: a
coset $g'P$ for a randomly chosen $g'$; its $79$ $5$-regular members are the crossed boxes.}\label{fig:coset}
\end{figure}

\section{No bad coset below \texorpdfstring{$2p$}{2p}: partial results}\label{sec:below}
Throughout, $(\varphi,w)$ is a pair as in Question~\ref{conj:main}, of total weight $p+r$ with $0\le
r\le p-1$, and $e=w-1$. By Lemma~\ref{lem:range}, statements about all such pairs are statements about
all cosets at the degrees below $2p$. Four facts hold for every pair.
\begin{enumerate}
\item[(A)] Every $y$ is a fixed point of $\sigma_s$ for exactly one $s$, namely $s=y-\varphi(y)$.
\item[(B)] The number of cycles of $\sigma_s$ has the same parity for all $s$: $\sigma_s$ is $\varphi$
followed by a translation, and a translation of $\Z_p$ is an even permutation.
\item[(C)] If the pair is bad, let $D_s$ be the cycle of $\sigma_s$ of weight $p$ (unique, since the total
is below $2p$) and $E_s$ its complement, of weight $r$. Then every fixed point of $\sigma_s$ lies in $E_s$,
and $w(y)\le r$ for all $y$.
\item[(D)] If the pair is bad and $r\ge1$, the $p$ sets $E_s$ are pairwise distinct, and so are the $p$
cycles $D_s$.
\end{enumerate}

\begin{proof}[Proof of \textup{(C)}]
If $w(y)>p$, no cycle through $y$ has weight $p$ and the rest weighs less than $p$, so the pair is not
bad. If $w(y)=p$, take $s$ for which $y$ is not fixed (by (A), all but one): $D_s$ cannot contain $y$,
since then $D_s=\{y\}$, and cannot avoid it, since the rest weighs $r<p$. So $w(y)<p$ for all $y$; a fixed
point is a cycle of weight $\ne p$ and lies in $E_s$; and by (A) every $y$ lies in some $E_s$, so
$w(y)\le r$.
\end{proof}

\begin{proof}[Proof of \textup{(D)}]
$E_s$ is a union of cycles of $\sigma_s$, so $\varphi(E_s)+s=E_s$. If $E_s=E_t=U$ with $s\ne t$, then
$U=\varphi(U)+s=(\varphi(U)+t)+(s-t)=U+(s-t)$. A subset of $\Z_p$ mapped to itself by a non-zero
translation is empty or all of $\Z_p$, since $s-t$ generates $\Z_p$. But $U$ is not empty, as its weight
is $r\ge1$, and not $\Z_p$, as $D_s$ is not empty. The $D_s$ are the complements of the $E_s$.
\end{proof}

Fact (D) is not used below.

\begin{theorem}\label{thm:r3}
No pair $(\varphi,w)$ of total weight $p+r$ with $r\le3$ \textup{(}and $r\le p-1$\textup{)} is bad. Hence
there is no bad coset at $n$ for $p\le n\le p+3$, $n<2p$.
\end{theorem}

\begin{proof}
Suppose the pair is bad. Call $y$ light if $w(y)=1$ and heavy otherwise. $E_s$ is a union of cycles of
$\sigma_s$, and $\sigma_s$ has one cycle more than it has inside $E_s$.

$r=0$: every $E_s$ is empty, so no $\sigma_s$ has a fixed point, against (A).

$r=1$: by (C) all weights are at most $1$, so the total is at most $p$.

$r=2$: by (C) the heavy points are $y_1,y_2$, of weight $2$. For the $s$ fixing $y_1$, $E_s=\{y_1\}$ and
$\sigma_s$ has $2$ cycles; by (B) every $\sigma_s$ has an even number of cycles. If a light point were fixed
by some $\sigma_s$, then $E_s$ would consist of two light points, both fixed, and $\sigma_s$ would have $3$
cycles. So no light point is ever fixed, against (A), since there are $p-2\ge1$ light points.

$r=3$ (so $p\ge5$): by (C) the heavy weights are $\{3,2\}$ or $\{2,2,2\}$.
\emph{Weights $3,2$ at $y_1,y_2$.} The $s$ fixing $y_1$ has $E_s=\{y_1\}$: $2$ cycles. The $s$ fixing $y_2$
has $E_s=\{y_2,u\}$ with $u$ light, both fixed: $3$ cycles. This contradicts (B).
\emph{Weights $2,2,2$.} The $s$ fixing $y_1$ has $E_s=\{y_1,u\}$ with $u$ light, both fixed: $3$ cycles.
So every $\sigma_s$ has an odd number of cycles and exactly $2$ cycles inside $E_s$. Then $E_s$ is a heavy
point and a light point, both fixed, or three light points forming a fixed point and a $2$-cycle. Either
way $\sigma_s$ has exactly one light fixed point. Over the $p$ values of $s$ this gives $p$ light fixed
points, but by (A) their number is the number of light points, $p-3$.

The statement on cosets follows from Lemma~\ref{lem:range}.
\end{proof}

\begin{theorem}[Affine return maps]\label{thm:affine}
Let $\varphi(y)=cy+b$ with $c\ne0$. Then no pair $(\varphi,w)$ with $\sum w<2p$ is bad.
\end{theorem}

\begin{proof}
Let $d$ be the multiplicative order of $c$, $H=\langle c\rangle$ and $m=(p-1)/d$. Put
$A=\sum_y e(y)^2$ and, for a set $C$, $e(C)=\sum_{y\in C}e(y)$. Suppose the pair is bad.

\emph{Step 0: $c=1$.} For $s\ne-b$, $\sigma_s$ is one cycle of weight $p+r$, so $r=0$. Then $\sigma_{-b}$ is
the identity and all its cycles have weight $1\ne p$. From now on $c\ne1$.

\emph{Step 1: circles.} $\sigma_s$ fixes $z=(b+s)/(1-c)$, and $\sigma_s(y)-z=c(y-z)$. So the other cycles are
the $m$ circles $z+uH$, $u\ne0$, of $d$ points each, and $z$ runs through $\Z_p$ with $s$. A circle $C$ has
weight $d+e(C)$, so it has weight $p$ if and only if $e(C)=M:=p-d$. Suppose some point $z_0$ has weight
$p$, that is $e(z_0)=p-1=r$. Then $e$ vanishes elsewhere, and around a centre $z\ne z_0$ the fixed point
has weight $1$ and the circles have $e$-mass $0$ or $p-1$, never $M$ (as $1<d<p$): the pair would not be
bad. So for every centre $z$ there is a circle $C_z$ around $z$ with $e(C_z)=M$. Put $f=r-M$; then $0\le
f\le d-1$.

\emph{Step 2: Lemma A.} $z\notin C_z$, so $e(z)\le f$ for every $z$. Hence $M=e(C_z)\le df\le d(d-1)$, and
$A\le fr$. In particular $p\le d^2$, so $m<d$.

\emph{Step 3: $m=1$.} The only circle around $z$ is $\Z_p\setminus\{z\}$ and $M=1$, so $e(z)=r-1$ for all
$z$; summing gives $r=p(r-1)$, that is $r(p-1)=p$, which is impossible.

\emph{Step 4: counting.} Two points $y\ne y'$ lie on a common circle around $z$ if and only if
$(y-z)/(y'-z)=\eta$ for some $\eta\in H\setminus\{1\}$, that is $z=(y-\eta y')/(1-\eta)$: for exactly $d-1$
centres. A point lies on a circle around each of the $p-1$ other centres. So, summing over all circles,
\[
\sum_C e(C)^2=(p-1)A+(d-1)(r^2-A)=(p-d)A+(d-1)r^2.
\]
The circles $C_z$ contribute $pM^2$ to the left side. With $A\le fr$,
\begin{equation}\label{eq:count}
pM^2\le(p-d)A+(d-1)r^2\le Mfr+(d-1)r^2.
\end{equation}

\emph{Step 5: $m\ge4$.} The right side of \eqref{eq:count} grows with $f$ (with $r=M+f$). At $f=d-1$ we
have $r=p-1=md$, and the right side is $(d-1)(p-1)(2p-d-1)=md(d-1)\bigl((2m-1)d+1\bigr)<m(2m-1)d^3$. The
left side is $(md+1)\bigl((m-1)d+1\bigr)^2>m(m-1)^2d^3$. Since $(m-1)^2\ge2m-1$ for $m\ge4$,
\eqref{eq:count} fails.

\emph{Step 6: $m=2$.} By Step 2, $d>2$, so $p\ge7$. $H$ is the set of non-zero squares; let $\chi$ be the
quadratic character and $G(z)=\sum_y e(y)\chi(y-z)$, the difference of the $e$-masses of the two circles
around $z$. These masses add to $r-e(z)$ and one of them is $M$, so $|G(z)|=q+e(z)$ with $q:=2M-r=p+1-r>0$.
Since $\sum_z\chi(y-z)\chi(y'-z)$ equals $p-1$ for $y=y'$ and $-1$ otherwise, $\sum_zG(z)^2=pA-r^2$. Hence
$pq^2+2qr+A=pA-r^2$, that is
\[
(p-1)A=(p-1)q^2+(q+r)^2=(p-1)q^2+(p+1)^2,\qquad A=q^2+p+3+\frac{4}{p-1}.
\]
For $p\ge7$ this is not an integer.

\emph{Step 7: $m=3$.} Here $p=3d+1$, $M=2d+1$ and $f\le d-1$.

\emph{Lemma B.} Any three distinct points have a centre $z$, different from them, around which they lie on
three different circles. Indeed, by Step 4 each of the three pairs shares a circle for $d-1$ centres, and
$3(d-1)<3d-2=p-3$. Around such a centre there are three circles, one point on each, so $C_z$ contains
exactly one of the three points; the other two lie outside $C_z$, where the $e$-mass is $f$. So among any
three points two have $e$-sum at most $f$. With the values of $e$ sorted as $e_1\ge e_2\ge e_3\ge\cdots$
this gives $e_2+e_3\le f$, and $e_1\le f$ by Lemma A.

\emph{Upper bound.} $A\le e_1^2+e_2^2+e_3(r-e_1-e_2)$. This grows with $e_1$ (as $e_1\ge e_3$), so $A\le
f^2+e_2^2+e_3(M-e_2)$, which grows with $e_3\le\min(e_2,f-e_2)$. For $e_2=t\le f/2$ we get $A\le
f^2+tM\le f^2+fM/2$. For $t\ge f/2$ we get $A\le f^2+t^2+(f-t)(M-t)$, convex in $t$, with the values
$f^2+fM/2$ at $t=f/2$ and $2f^2$ at $t=f$; and $2f^2\le f^2+fM/2$ since $M>2f$. So $A\le f^2+fM/2$.

\emph{Lower bound.} Let $\chi$ be a character of $\Z_p^*$ of order $3$ with kernel $H$, extended by
$\chi(0)=0$, and $\omega=e^{2\pi i/3}$. Then $G(z)=\sum_ye(y)\chi(y-z)=m_0+\omega m_1+\omega^2m_2$, where
$m_j$ is the $e$-mass of the circle around $z$ on which $\chi(y-z)=\omega^j$, and
$|G|^2=\sum m_i^2-\sum_{i<j}m_im_j$. Since $\sum_z\chi(y-z)\overline{\chi(y'-z)}$ equals $p-1$ for $y=y'$
and $-1$ otherwise, $\sum_z|G(z)|^2=pA-r^2$. The masses are $M,a,b$ with $a+b=g_z:=f-e(z)$, so
$|G(z)|^2=M^2-Mg_z+g_z^2-3ab$. With $\sum_zg_z=pf-r$ and $\sum_zg_z^2=pf^2-2fr+A$ this gives
\[
(p-1)A=(p+2)M^2-(p-1)Mf+(p-1)f^2-3\Pi,\qquad \Pi=\sum_z a_zb_z\le\tfrac14\sum_z g_z^2\le\tfrac14pf^2,
\]
where the last step uses $0\le g_z\le f$, which is Lemma A.
Hence $(p-1)A\ge(p-1)(M-f/2)^2+3(M^2-f^2/4)$, so $A>(M-f/2)^2$.

\emph{Conclusion.} $(M-f/2)^2-(f^2+fM/2)=M^2-\tfrac32Mf-\tfrac34f^2$ grows with $M$ for $M\ge2f$ and equals
$f^2/4\ge0$ at $M=2f$; and $M>2f$. So $A>(M-f/2)^2\ge f^2+fM/2\ge A$, a contradiction.

Steps 0, 3, 5, 6 and 7 cover $c=1$ and every $m$.
\end{proof}

Theorems~\ref{thm:r3} and \ref{thm:affine} prove Theorem~C.

\begin{remark}[What a positive answer must use]\label{rem:noslack}
(a) \emph{No slack.} Let $T$ be the number of $s$ for which $\sigma_s$ has a cycle of weight $p$. A
positive answer says $T\le p-1$, and $T=p-1$ occurs: for $\varphi=\mathrm{id}$, $r=0$; and for $\varphi(y)=-y$
with one point of weight $p-1$ and all others of weight $1$.
(b) \emph{Two points of weight $3$.} The first total weight not settled by Theorem~\ref{thm:r3} is
$p+4$. Take the case of two points of weight $3$. A cycle of weight $p$ has $j$
heavy and $p-3j$ light points with $j=1$ or $2$ (for $j=0$ it would need $p$ light points), so it is a
cycle of $p-2$ points through exactly one heavy point or a cycle of $p-4$ points through both; the latter requires $p\ge7$. One may
take the heavy points to be $0$ and $1$ and $\varphi(0)=0$: for $A(y)=ay+t$ with $a\ne0$, the pair
$(A\varphi A^{-1},w\circ A^{-1})$ has the return maps $A\sigma_{s/a}A^{-1}$, and replacing $\varphi$ by
$\varphi-\varphi(0)$ only renames the $\sigma_s$.
(c) \emph{Cycles, not invariant sets.} For $p=5$, $\varphi(y)=-y$, $w=(2,2,2,2,1)$, every $\sigma_s$ has an
invariant set of weight $5$ and none has a cycle of weight $5$.
(d) \emph{Integers.} With real weights at least $1$ the statement fails: $p=5$, $\varphi(y)=2y$, all
weights $5/4$, total $6.25$; every $\sigma_s$ has a $4$-cycle of weight $5$.
\end{remark}

\section{The least degree}\label{sec:least}
The statements of this section are about all cosets of a Sylow $p$-subgroup.

\begin{theorem}[Computer-assisted]\label{thm:least}
The least $n$ with a bad coset is $8$ for $p=3$, $18$ for $p=5$, $16$ for $p=7$ and $24$ for $p=11$.
\end{theorem}

\begin{proof}
Bad cosets at these degrees: Theorem~\ref{thm:refl} at $p=3$ ($r=2$, $n=8$), Remark~\ref{rem:small} at
$p=5,7,11$. Below them there is no bad coset at $n<p$ (Corollary~\ref{cor:small}(a)), and from $p$ on we use
exhaustive enumeration of cosets, reduced as follows; Table~\ref{tab:runs} gives the counts.
For $p=3$: all cosets for $n=5$ and $n=7$, which cover $3\le n\le7$ by Corollary~\ref{cor:small}(b).
For $p=5$: the runs at $n=9$ and $n=14$ cover $5\le n\le14$ by Corollary~\ref{cor:small}(b); $n=15$ in full;
$n=16$ by the case $g(q)=(1,0)$ and Lemma~\ref{lem:one}; $n=17$ by the three cases of
Proposition~\ref{prop:two}.
For $p=7$: the run at $n=13$ covers $7\le n\le13$; $n=14$ in full; $n=15$ by the case $g(q)=(1,0)$ and
Lemma~\ref{lem:one}.
For $p=11$: $11\le n\le21$ by Lemma~\ref{lem:range} and Proposition~\ref{prop:p1113}, and $n=22,23$ by
Proposition~\ref{prop:p11}, both below.
The test applied to each coset is whether every member has a cycle whose length is divisible by $p$.
\end{proof}

This proves Theorem~B. Every degree used in the proof was enumerated by two programs written
independently; at $p=11$ the two programs rest on the same reduction, proved by hand in
Proposition~\ref{prop:p11}. Where both enumerated the same set of cosets their counts agree; where one enumerated
classes up to symmetry or a reduced case and the other all cosets ($p=5$, $n=16$; $p=7$, $n=13$ and
$15$), only the result, no bad coset, can be compared, and it agrees. The programs, commands, logs and
running times are in the computation package described in Appendix~\ref{sec:history}.

\begin{table}[ht]
\centering\small
\begin{tabular}{cclc}
\toprule
$p$ & $n$ & cosets enumerated & bad\\
\midrule
3 & 5, 7 & 40; 560 (all) & 0\\
3 & 8 & 4,480 (all) & 24\\
5 & 9 & 72,576 (all) & 0\\
5 & 14 & 3,487,131,648 (all) & 0\\
5 & 15 & 10,461,394,944 (all) & 0\\
5 & 16 & 10,461,394,944 (case $g(q)=(1,0)$) & 0\\
5 & 17 & $3\times10{,}461{,}394{,}944$ (three cases) & 0\\
7 & 13 & 889,574,400 (all) & 0\\
7 & 14 & 1,779,148,800 (all) & 0\\
7 & 15 & 1,779,148,800 (case $g(q)=(1,0)$) & 0\\
11 & 22 & 273,611,520 representatives (reduced, Proposition~\ref{prop:p11}) & 0\\
11 & 23 & 14,840,340,480 representatives (reduced, Proposition~\ref{prop:p11}) & 0\\
\bottomrule
\end{tabular}
\caption{Exhaustive coset enumerations behind Theorem~\ref{thm:least}. At $p=11$ the counts are of tested coset representatives, one per placement; two of them may lie in one coset.}\label{tab:runs}
\end{table}

\begin{proposition}[Computer]\label{prop:p1113}
For $p=11$ and $p=13$ the answer to Question~\ref{conj:main} is yes: no pair $(\varphi,w)$ with
$\sum w<2p$ is bad.
\end{proposition}

The search runs over the pairs $(\varphi,e)$ of Lemma~\ref{lem:range} with $\sum e\le p-1$. Replacing
$\varphi$ by $\varphi+t$ only renames the $\sigma_s$, so $\varphi(0)=0$ may be assumed; a relabelling
$y\mapsto uy+t$, $u\ne0$, followed by the translation that restores $\varphi(0)=0$, maps bad pairs to bad
pairs, so one $\varphi$ from each class suffices, weighted by the size of its class. There are $33{,}398$
classes at $p=11$, of total size $10!$, and $3{,}074{,}768$ at $p=13$, of total size $12!$; the numbers of
classes at $p=11$ and at $p=13$ equal the counts by Burnside's lemma. Inversion also
preserves the counts below: send $(\varphi,e)$ to $(\varphi^{-1},e\circ\varphi^{-1})$; the cycles of
$y\mapsto\varphi^{-1}(y)-s$ are the sets $C-s$ for the cycles $C$ of $\sigma_s$, and $\varphi^{-1}(C-s)=C$, so
corresponding cycles have the same weight;
adding it gives $17{,}026=(33{,}398+654)/2$ classes at $p=11$, $654$ of the $33{,}398$ classes being mapped to
themselves by inversion. Some of the programs below use this coarser reduction.

Let $T$ be the number of $s$ for which $\sigma_s$ has a cycle of weight $p$; a pair is bad when $T=p$.
Two programs written independently find no bad pair at $p=11$ and at $p=13$. At $p=11$ two programs
agree on the whole distribution of $T$ over all pairs with $\varphi(0)=0$; one of them uses the
$17{,}026$ class representatives listed by the other, after checking that their classes are disjoint and
have total size $10!$. Without shared input, the counts $1{,}519$ for $T=10$ and $0$ for $T=11$ were
confirmed by a run over all $10!$ maps. At $p=13$ the two programs agree on the number of pairs with $\varphi(0)=0$ and
$T=12$ ($11{,}480$) and with $T=13$ ($0$), and on the number $111{,}164$ of pairs with $T\ge11$, of which
$99{,}684$ have $T=11$. The second program reduces by a different group and enumerates
$239{,}523{,}846$ classes of all $13!$ permutations of $\Z_{13}$ under a group of order $26$, again the number given by Burnside's lemma. The programs and logs are in the
computation package described in Appendix~\ref{sec:history}.

At $p=11$ there is a bad coset at $n=24$ (Remark~\ref{rem:small}), so by
Corollary~\ref{cor:small}(a), Lemma~\ref{lem:range} and Proposition~\ref{prop:p1113} the least degree is
$22$, $23$ or $24$. The next proposition rules out $22$ and $23$.

\begin{proposition}[Reduction proved by hand; computer, two programs]\label{prop:p11}
For $p=11$ there is no bad coset at $n=22$ or $n=23$.
\end{proposition}

\begin{proof}[Reduction]
Here $P=\langle a_1,a_2\rangle\cong C_{11}^2$, where $a_j$ is $x\mapsto x+1$ on the block $B_j$; at $n=23$
the extra point $q$ is fixed by $P$. Since $n\le23$, a cycle of length divisible by $11$ has length $11$
or $22$. Let $gP$ be a coset and write its members as $g\,a_1^s a_2^t$.

(i) \emph{At $n=23$ we may assume $g(q)\in B_1$.} If $g(q)=q$, every member fixes $q$ and the coset
restricts to one at $n=22$ with the same orders. Otherwise $g(q)$ is a block point, and exchanging the
blocks, which normalises $P$ and fixes $q$, moves it into $B_1$ (Lemma~\ref{lem:inv}(c)). From now on $g$
is the representative after this exchange.

(ii) \emph{If $g(B_2)=B_2$, the coset is not bad.} Then $g$ also maps the complement $C$ of $B_2$ ($B_1$,
or $B_1\cup\{q\}$) onto itself, and $g\,a_1^sa_2^t$ is the product of $g|_C\,a_1^s$ and $g|_{B_2}\,a_2^t$,
which have disjoint supports. These run over cosets at degrees $11$ or $12$ and $11$, which are not bad
by Theorem~\ref{thm:r3}; choosing $s$ and $t$ separately gives a member without a cycle of length
divisible by $11$. So assume $g(B_2)\ne B_2$. Then no member has a cycle inside $B_2$ of length $11$.

(iii) \emph{Return map.} Fix $t$. For $y\in B_1$ let $\varphi_t(y)$ be the first point of $B_1$ on the path
of $y$ under $g\,a_2^t$, and $w_t(y)\ge1$ the number of steps to reach it. Since $a_1^s$ acts only on
$B_1$, the first-return argument of the proofs of Lemma~\ref{lem:chain} and Lemma~\ref{lem:range} shows that the cycles of $g\,a_1^sa_2^t$ meeting $B_1$
correspond to the cycles of $y\mapsto\varphi_t(y)+s$, with lengths the weights $w_t$ of those cycles. By
(i) and (ii) the other cycles lie in $B_2$ and have length below $11$.

(iv) \emph{The case $t=0$.} If $gP$ is bad, then for every $s$ some cycle of $y\mapsto\varphi_0(y)+s$ has
weight $11$ or $22$. Let $S=\sum_y w_0(y)\le n$. If $S<22$, a weight divisible by $11$ must be $11$, and
$(\varphi_0,w_0)$ would be a bad pair, which Proposition~\ref{prop:p1113} excludes. So $S=22$ at $n=22$,
every point of $B_2$ lying on a return path; and $S\in\{22,23\}$ at $n=23$, where $S=22$ leaves exactly
one point $b_0$ of $B_2$ off the paths, with $g(b_0)=b_0$.

(v) \emph{Symmetries.} Replacing $g$ by $g\,a_1^c$ (the same coset) and conjugating by an affine map
$y\mapsto uy+c'$ of $B_1$, which normalises $P$, we may take $\varphi_0(0)=0$ and one $\varphi_0$ from
each class under affine relabelling, keeping every weight function. Conjugation by an affine map of
$B_2$ normalises $P$, does not change $(\varphi_0,w_0)$, and acts sharply $2$-transitively on $B_2$;
so two chosen points of $B_2$ on the paths may be labelled $0$ and $1$, or $b_0=0$ when $S=22$ at
$n=23$.

A coset at $n=22$ or $23$ that is bad is therefore given by a pair $(\varphi_0,w_0)$ as in (iv), up to
(v), together with a placement of the points of $B_2$ (and $q$, as the last point before $B_1$ on some
path, by (i)) on the return paths, and all $121$ members of that coset have a cycle of length divisible
by $11$.
\end{proof}

\emph{Computation.} The first stage runs over the $33{,}398$ classes of $\varphi_0$ (of total size $10!$)
and all weights with $11\le S\le23$, and keeps the pairs in which every $\varphi_0+s$ has a cycle of
weight $11$ or $22$. It finds none with $S\le21$, in agreement with Proposition~\ref{prop:p1113}; $754$
with $S=22$; and $38$ with $S=23$. Over all $10!$ maps, without the class reduction, these are $44{,}990$
and $3{,}520$ pairs. The second stage builds, for each kept pair, every placement allowed by (i) and
(v) and tests all $121$ members: $273{,}611{,}520=754\cdot9!$ coset representatives at $n=22$ and
$14{,}840{,}340{,}480$ at $n=23$, none bad (two representatives may lie in one coset). Two programs written independently from the reduction give the same counts at each
stage and the same list of $792$ kept pairs; both rest on the reduction above. As controls, the test
finds all $121$ members of the coset at $n=24$ of Remark~\ref{rem:small} singular, and one of the programs
reproduces brute force over all $n!$ permutations at $p=3$ ($n=6,7$) and $p=5$ ($n=10,11$). The programs
and logs are in the computation package described in Appendix~\ref{sec:history}.

\section{Degree \texorpdfstring{$2p+2$}{2p+2}}\label{sec:2p2}

The statements of this section are about chain elements with two blocks at degree $2p+2$, not about
all cosets at that degree. Such a chain element has $k=2$ blocks and $r=2$ extra points, so either $e=2$
at one point or $e=1$ at two points $u\ne v$, the \emph{marks}.

\begin{lemma}[One point]\label{lem:onept}
Let $p$ be an odd prime, $n=2p+2$, and let $g=g(\varphi,e)$ have $k=2$ and $e=2$ at a single point $u$.
Then $gP$ is not bad.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:chain} the member with shift $s$ has a cycle of length $2|Z|+e(Z)$ for each cycle $Z$ of
$\sigma_s$. Take the $s$ for which $\sigma_s$ fixes $u$ (fact (A) of Section~\ref{sec:below}). The cycle
$\{u\}$ gives length $4$, and every other cycle $Z$ gives $2|Z|$ with $1\le|Z|\le p-1$. No odd prime divides $4$, and
$p$ does not divide $2|Z|$ when $1\le|Z|\le p-1$. So this member is $p$-regular.
\end{proof}

\begin{lemma}[Criterion]\label{lem:crit2p2}
Let $n=2p+2$ and let $g=g(\varphi,e)$ have $k=2$ and $e=1$ at the marks $u\ne v$. Then $gP$ is bad if and
only if every $\sigma_s$ has a cycle of $(p-1)/2$ points containing exactly one mark, or a cycle of $p-1$
points containing both.
\end{lemma}

\begin{proof}
A cycle $Z$ of $\sigma_s$ with $j$ marks gives length $2|Z|+j\le2p+2<3p$, so it is divisible by $p$ only if
it equals $p$ or $2p$. For $j=0$ this needs $|Z|=p$, impossible as $Z$ would contain the marks; for $j=1$
the length is odd, so it must be $p$, that is $|Z|=(p-1)/2$; for $j=2$ it is even, so it must be $2p$, that is
$|Z|=p-1$. Apply Lemma~\ref{lem:chain}.
\end{proof}

A \emph{solution} at $p$ is a pair $(\varphi,\{u,v\})$ with $\varphi(0)=0$ satisfying
Lemma~\ref{lem:crit2p2}.

\begin{proposition}[Affine return maps at degree $2p+2$]\label{prop:2p2}
Let $p\ge5$, $\varphi(y)=cy+b$ with $c\ne0$, and $u\ne v$ in $\Z_p$. The chain element with two blocks,
$e(u)=e(v)=1$ and $e=0$ elsewhere, at $n=2p+2$, is not bad.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:chain} the member with shift $s$ has the cycle lengths $2|Z|+|Z\cap\{u,v\}|$, $Z$ a
cycle of $\sigma_s$. We name an $s$ for which none of them is divisible by $p$. If $c=1$, take $s=-b$: then
$\sigma_s$ is the identity and the lengths are $2$ and $3$. If $c\ne1$, of order $d\ge2$, $H=\langle
c\rangle$: as in Step 1 of Theorem~\ref{thm:affine}, $\sigma_s$ has the fixed point $z=(b+s)/(1-c)$, the
other cycles are the circles $z+xH$ of $d$ points each, and $z$ runs through $\Z_p$ with $s$. The fixed
point gives length $2$ or $3$, a circle with $j\le2$ marks gives $2d+j$. As $p\ge5$, the lengths $2$ and $3$
are not divisible by $p$. If $d\le(p-1)/3$, then $2d+2<p$ and every $s$ will do. If $d=p-1$, take $z=u$:
the lengths are $3$ and $2(p-1)+1=2p-1$. If $d=(p-1)/2$, then $d\ge2$ and there is $\eta\in H$ with
$\eta\ne1$. Take $z=(u-\eta v)/(1-\eta)$. Then $u-z=\eta(v-z)\ne0$, so the marks lie on one circle and the
lengths are $2$, $2d+2=p+1$ and $2d=p-1$.
\end{proof}

For $p=3$ the statement is false: $\varphi(y)=-y$ with any two marks is the case $r=2$ of
Theorem~\ref{thm:refl}.

\begin{proposition}[One exchange]\label{prop:exch}
Let $p\ge5$, $h=(p-1)/2$, and $\chi$ the Legendre symbol modulo $p$, with $\chi(0)=0$. Let $A(y)=cy+b$
with $c\ne0$, let $x_1\ne x_2$ in $\Z_p$, and let $\varphi$ be $A$ with the values at $x_1$ and $x_2$
exchanged: $\varphi(x_1)=A(x_2)$, $\varphi(x_2)=A(x_1)$, and $\varphi(y)=A(y)$ otherwise. Let $u\ne v$ be
the marks, and put $f(z)=\chi\bigl((x_1-z)(x_2-z)\bigr)$.
\begin{enumerate}
\item[(a)] The chain element is bad if and only if $c$ has order $h$ and the following hold.
\begin{enumerate}
\item[(C1)] Exactly one $m\in\{u,v\}$ has $\chi(m-x_1)=-\chi(x_2-x_1)$, and exactly one $m\in\{u,v\}$ has
$\chi(m-x_2)=-\chi(x_1-x_2)$.
\item[(C2)] $f(u)\ne-1$ and $f(v)\ne-1$.
\item[(C3)] For every $z$ with $f(z)=1$, exactly one $m\in\{u,v\}$ has $\chi(m-z)=-\chi(x_1-z)$.
\end{enumerate}
These conditions do not involve $b$, nor $c$ beyond its order, and they are invariant under a map
$y\mapsto ay+t$, $a\ne0$, applied to $x_1,x_2,u,v$.
\item[(b)] Such $x_1,x_2,u,v$ exist if and only if $p=7$ or $p=11$. For $(x_1,x_2)=(0,1)$ the marks are
$\{2,6\}$ at $p=7$ and $\{4,8\}$ at $p=11$, and there is no other pair of marks.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\tau$ be the transposition $(x_1\,x_2)$, so $\varphi=A\circ\tau$ and $\sigma_s=A_s\circ\tau$ with
$A_s=A+s$. Call a cycle of $\sigma_s$ \emph{good} if it has $h$ points and exactly one mark, or $p-1$
points and both marks. By Lemma~\ref{lem:crit2p2} the chain element is bad if and only if every
$\sigma_s$ has a good cycle. We use the rule $(\ast)$: for a permutation $\rho$, the cycles of $\rho\circ\tau$
are those of $\rho$, except that a cycle of $\rho$ through both $x_1$ and $x_2$ is cut into two cycles, and
the two cycles of $\rho$ through $x_1$ and through $x_2$, if different, are joined into one.

\emph{The case $c=1$.} For $s=-b$ we have $\sigma_s=\tau$, with cycles of $2$ points and of $1$ point. For
$p\ge7$ none is good, as $h\ge3$. For $p=5$ the $2$-cycle is good only if exactly one of $x_1,x_2$ is a
mark. But for $b+s=x_2-x_1$ the map $\sigma_s(y)=\tau(y)+b+s$ fixes $x_2$ and moves the other four points
in one cycle ($x_1\mapsto x_1+2\delta\mapsto x_1+3\delta\mapsto x_1+4\delta\mapsto x_1$ with
$\delta=x_2-x_1$), which is good only if $x_2$ is not a mark; and $b+s=x_1-x_2$ shows in the same way that
$x_1$ is not a mark. Not bad.

\emph{The case $c\ne1$, of order $d$, $H=\langle c\rangle$.} As in Proposition~\ref{prop:2p2}, $A_s$ has the
fixed point $z=(b+s)/(1-c)$, its other cycles are the circles $z+xH$ of $d$ points each, and $z$ runs
through $\Z_p$ with $s$. As $d$ divides $p-1$, either $d=p-1$, or $d=h$, or $d\le(p-1)/3$.

$d=p-1$: take $z=x_1$. Then $A_s$ has the cycles $\{x_1\}$ and $\Z_p\setminus\{x_1\}$, and by $(\ast)$
$\sigma_s$ is one cycle of $p$ points, which is not good. Not bad.

$2\le d\le(p-1)/3$: take $\eta\in H$, $\eta\ne1$, and $z=(x_1-\eta x_2)/(1-\eta)$. Then
$x_1-z=\eta(x_2-z)\ne0$, so $x_1$ and $x_2$ lie on one circle, and by $(\ast)$ every cycle of $\sigma_s$
has at most $d<h$ points. Not bad.

$d=h$: now $H$ is the set of non-zero squares, and the two circles around $z$ are $\{y:\chi(y-z)=1\}$ and
$\{y:\chi(y-z)=-1\}$, of $h$ points each. The cycle $\{z\}$ is never good, as $h\ge2$. (i) $z=x_1$. By
$(\ast)$, $\{x_1\}$ and the circle through $x_2$ are joined into a cycle of $h+1$ points, which is not good
because $h<h+1<2h$. The other circle, $\{y:\chi(y-x_1)=-\chi(x_2-x_1)\}$, remains. So $\sigma_s$ has a good
cycle if and only if this circle holds exactly one mark. The same holds for $z=x_2$ with $x_1,x_2$
exchanged. This is (C1). (ii) $z\ne x_1,x_2$ and $f(z)=-1$. Then $x_1$ and $x_2$ lie on different circles,
which are joined into the cycle $\Z_p\setminus\{z\}$ of $p-1$ points. It is good if and only if $z$ is not a
mark. This is (C2). (iii) $z\ne x_1,x_2$ and $f(z)=1$. Then $x_1$ and $x_2$ lie on one circle, which is cut
into two cycles of fewer than $h$ points. The other circle, $\{y:\chi(y-z)=-\chi(x_1-z)\}$, remains. So
$\sigma_s$ has a good cycle if and only if this circle holds exactly one mark. This is (C3). This proves
(a). The invariance holds because $\chi(am-az)=\chi(a)\chi(m-z)$ and $\chi(a)^2=1$.

\emph{Proof of \textup{(b)}.} Let $x_1,x_2,u,v$ satisfy (C3). Put $T=\{x_1,x_2,u,v\}$,
$g_1(z)=(z-x_1)(z-x_2)$, $g_2(z)=(z-u)(z-v)$, $F=\chi\circ g_1=f$ and $G=\chi\circ g_2$. If $z\notin T$ and
$F(z)=1$, then by (C3) one of $\chi(u-z),\chi(v-z)$ equals $-\chi(x_1-z)$ and the other, being non-zero,
equals $\chi(x_1-z)$, so $G(z)=-1$. Hence no $z\notin T$ has $F(z)=G(z)=1$, that is,
\begin{align*}
0=\sum_{z\notin T}\bigl(1+F(z)\bigr)\bigl(1+G(z)\bigr)
&=p+\sum_zF(z)+\sum_zG(z)+S-\sum_{z\in T}\bigl(1+F(z)\bigr)\bigl(1+G(z)\bigr),\\
S&=\sum_{z\in\Z_p}\chi\bigl(g_1(z)g_2(z)\bigr).
\end{align*}
For $a\ne a'$ and $z\ne a'$ we have $(z-a)(z-a')=(z-a')^2\bigl(1+\tfrac{a'-a}{z-a'}\bigr)$, and
$w=1+\tfrac{a'-a}{z-a'}$ runs over all $w\ne1$; so $\sum_z\chi\bigl((z-a)(z-a')\bigr)=\sum_{w\ne1}\chi(w)=-1$, so $\sum_zF(z)=\sum_zG(z)=-1$. For $z\in T$ one of
$F(z),G(z)$ is $0$, so the term is at most $2$. Therefore
\begin{equation}\label{eq:weil}
0\ge p-2+S-2|T|.
\end{equation}
If $|T|=4$, the polynomial $g_1g_2$ is monic with four simple roots, so it is not a square, and Weil's
bound, in the form stated as \cite[Theorem~A.1]{EFM} ($|S|\le(e-1)\sqrt p$ for a monic polynomial with $e$
distinct roots that is not a square), gives $|S|\le3\sqrt p$. Then \eqref{eq:weil} reads $p-3\sqrt p-10\le0$, so
$\sqrt p\le5$ and $p\le23$. If $|T|=3$, say $g_1=(z-w)(z-a)$ and $g_2=(z-w)(z-a')$ with $a\ne a'$, then
$\chi(g_1g_2)(z)=\chi\bigl((z-a)(z-a')\bigr)$ for $z\ne w$, so $S=-1-\chi\bigl((w-a)(w-a')\bigr)\ge-2$, and
\eqref{eq:weil} gives $p\le10$. If $|T|=2$, then $g_1=g_2$, $S=p-2$, and \eqref{eq:weil} gives $2p\le8$,
which is impossible. So there is no solution for $p\ge29$. For $5\le p\le23$ one may take
$(x_1,x_2)=(0,1)$ by the invariance, and (C1) to (C3), tested by machine for every pair $u<v$, hold only
for $p=7$ with $\{u,v\}=\{2,6\}$ and for $p=11$ with $\{u,v\}=\{4,8\}$.
\end{proof}

\begin{remark}[Solutions found by search]\label{rem:2p2data}
(a) With $\varphi(0)=0$, Proposition~\ref{prop:exch}(b) gives $21$ solutions for each of the two $c$ of
order $3$ at $p=7$, $42$ in all, and $55$ for each of the four $c$ of order $5$ at $p=11$, $220$ in all.
At $p=7$ these $42$ are all the solutions, by exhaustive enumeration of the $6!$ maps.
(b) There are $3$ solutions at $p=3$ ($\varphi=\mathrm{id}$ fails at every $s\ne0$, and $\varphi(y)=-y$ is
Theorem~\ref{thm:refl}) and none at $p=5$ (Theorem~\ref{thm:least}). Exhaustive enumeration of the
$(p-1)!$ maps with $\varphi(0)=0$ and all pairs of marks finds $220$ and $0$ solutions at $p=11$ and $13$; so at $p=11$ all solutions are those of Proposition~\ref{prop:exch},
and at $p=13$ there are none. So bad chain
cosets with two blocks at degree $2p+2$ exist for $p=3,7,11$ and not for $p=5,13$. At $p=13$ bad cosets at
$n=26,27,28$ that are not chain elements are not excluded. No rule in $p$ is proved.
\end{remark}

\section{Sizes of \texorpdfstring{$p$}{p}-singular families}\label{sec:sizes}
The statements of this section are about all $p$-singular families, except where a restriction is
stated (Proposition~\ref{prop:M38}).

By Proposition~\ref{prop:max} and Theorem~\ref{thm:least}, a Sylow $p$-subgroup of $S_n$ is an
inclusion-maximal $p$-singular family for $p=5$ and all $n\le17$, but not at $n=18$. Maximum families
can be larger than the Sylow subgroup long before that. The maps $x\mapsto axb$ ($a,b\in S_n$) preserve
$p$-singularity, since $(axb)^{-1}(ayb)=b^{-1}(x^{-1}y)b$; so a maximum family may be taken to
contain the identity, and its other members then form a clique in the graph on the $p$-singular
elements of $S_n$ in which $x\sim y$ when $x^{-1}y$ is $p$-singular.

In the language of permutation codes, a $p$-singular family is an $(n,D)$-permutation code in the
sense of Bogaerts and Dukes \cite{BD}, with $D$ the set of conjugacy classes of elements of order
divisible by $p$. They use the quotients $xy^{-1}$; no inversion of the family is needed, since $xy^{-1}$
is conjugate to $(x^{-1}y)^{-1}$ and so has the same cycle type as $x^{-1}y$. In particular a $p$-singular
family is a permutation code of minimum Hamming distance at least $p$. This is a strict relaxation of the
class restriction: a code of minimum distance $5$ in degree $6$ can contain quotients of type $(3,2,1)$,
which are not $5$-singular. The upper bounds
below are of the Oddtown kind: a matrix indexed by the family is diagonal with non-zero diagonal, yet is
a sum of few matrices of rank one.

\begin{proposition}[Rank bound]\label{prop:binom}
For every prime $p$ and $n\ge2$, $M_p(n)\le\binom{2n-2}{n-1}$.
\end{proposition}

\begin{proposition}[Rank bound in characteristic $q$]\label{prop:binomq}
If a prime $q\ne p$ divides $n$, then $M_p(n)\le\binom{2n-4}{n-2}$.
\end{proposition}

Both follow from the next lemma.

\begin{lemma}[Rank lemma]\label{lem:rank}
Let $\mathbb F$ be a field containing an element $\zeta$ of multiplicative order $p$. Suppose $\mathbb F^n$,
with $S_n$ permuting coordinates, has an $S_n$-invariant flag in which one factor $W$ has dimension $d$
and every other factor is trivial. Then every $p$-singular family $F\subseteq S_n$ has $|F|\le\binom{2d}{d}$.
\end{lemma}

\begin{proof}
Let $\pi(\sigma)$ be the matrix of $\sigma\in S_n$ acting on $\mathbb F^n$ by permuting coordinates. A cycle of length $\ell$
contributes the factor $1-\zeta^\ell$ to $\det(I-\zeta\pi(\sigma))$, so
\[
\det\bigl(I-\zeta\pi(\sigma)\bigr)=\prod_{\text{cycles of }\sigma}\bigl(1-\zeta^{\ell}\bigr),
\]
which vanishes exactly when some cycle length is divisible by $p$, that is, when $\sigma$ is $p$-singular.

Let $\rho(\sigma)$ be the action of $\sigma$ on $W$. Since the
characteristic polynomial is multiplicative along an invariant flag, $\det(I-\zeta\pi(\sigma))=(1-\zeta)^{n-d}\det(I-\zeta\rho(\sigma))$, and $1-\zeta\ne0$, so
$\det(I-\zeta\rho(\sigma))=0$ exactly when $\sigma$ is $p$-singular, and $\det(I-\zeta\rho(1))=(1-\zeta)^d\ne0$.

Let $F$ be a $p$-singular family and $K(a,b)=\det\bigl(I-\zeta\rho(a^{-1}b)\bigr)$ for $a,b\in F$. Then $K$ is a
diagonal matrix with non-zero diagonal, of rank $|F|$. On the other hand
\[
\det(I-\zeta X)=\sum_{j=0}^{d}(-\zeta)^j\operatorname{tr}\Lambda^jX,\qquad
\operatorname{tr}\Lambda^j\bigl(\rho(a)^{-1}\rho(b)\bigr)=\sum_{I,J}\bigl[\Lambda^j\rho(a)^{-1}\bigr]_{IJ}\bigl[\Lambda^j\rho(b)\bigr]_{JI},
\]
where $I,J$ run over the $j$-subsets of a basis of $W$. Each term is a function of $a$ times a function of
$b$, a matrix of rank at most one, and there are $\binom dj^2$ terms. Hence
$|F|=\operatorname{rank}K\le\sum_j\binom dj^2=\binom{2d}{d}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:binom}]
Take $\mathbb F=\mathbb C$, $\zeta=e^{2\pi i/p}$ and $W$ the subspace of vectors with coordinate sum $0$,
$d=n-1$; the quotient $\mathbb F^n/W$ is trivial. Apply Lemma~\ref{lem:rank}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:binomq}]
If $n=2$, then $q=2$, $p$ is odd and $S_2$ has no $p$-singular element, so $M_p(2)=1=\binom00$. Let
$n\ge3$. Take $\mathbb F$ an algebraic closure of $\mathbb F_q$, which contains an element of order $p$ since
$q\ne p$. As $q\mid n$, the all-ones vector $\mathbf 1$ has coordinate sum $n=0$, so the flag
$0<\langle\mathbf 1\rangle<V_0<\mathbb F^n$, with $V_0$ the sum-zero subspace, is invariant with trivial
factors $\langle\mathbf 1\rangle$ and $\mathbb F^n/V_0$; take $W=V_0/\langle\mathbf 1\rangle$, $d=n-2$, and
apply Lemma~\ref{lem:rank}.
\end{proof}

At $n=6$ the bounds are $252$ and $70$, against the true values $11$ for $p=3$ and $9$ for $p=5$ below.
For $p=3$, Proposition~\ref{prop:binomq} applies at every $n\ge4$ except the powers of $3$; at $n=9$ only
Proposition~\ref{prop:binom} applies.

\begin{remark}[Earlier and elementary bounds]\label{rem:earlier}
Rank arguments of this kind go back to the Oddtown theorem \cite{Be}, the linear algebra method
\cite{BF} and Haemers' rank bound \cite{Ha}. Lindzey \cite[Theorem~15]{L} bounds $p$-singular families in
$\mathrm{GL}_n(q)$, $q$ a power of $p$, by the same method; it is a precedent for Lemma~\ref{lem:rank},
not a bound for $S_n$. Three elementary bounds apply to $S_n$.
\begin{enumerate}
\item[(a)] \emph{Permutation codes.} For $n\ge p$, two members of a $p$-singular family that agree on the
points $1,\dots,n-p+1$ differ by a permutation moving fewer than $p$ points, which has no cycle of length
divisible by $p$; so they are equal. The images of these $n-p+1$ points can be chosen in $n!/(p-1)!$ ways,
so $M_p(n)\le n!/(p-1)!$. This is the permutation-code bound for
minimum distance $p$ \cite{FD}.
\item[(b)] \emph{Hamming balls.} For $p=5$ the balls of radius $2$ around the members are disjoint and have
$1+\binom n2$ elements, so $M_5(n)\le n!/(1+\binom n2)$, smaller than $n!/24$ from $n=8$ on.
\item[(c)] \emph{Subgroups of order prime to $p$.} If $H\le S_n$ and $p\nmid|H|$, a $p$-singular family meets
each left coset $xH$ in at most one member, since two members in it differ by an element of $H$. So
$M_p(n)\le n!/|H|$. For $p=3$ and a Sylow $2$-subgroup $H$ of $S_{12}$, of order $2^{10}$, this gives
$M_3(12)\le467{,}775$; at $n=3,4$ it gives $M_3(n)\le3$. For $p=3$ and $n=3,\dots,12$ take $H$ to be $S_2$,
the dihedral group of order $8$, $5{:}4$ (twice), $5{:}4\times S_2$, a Sylow $2$-subgroup of $S_8$, $5{:}4\times D$
with $D$ dihedral of order $8$, $(5{:}4)\wr S_2$ (twice, with a fixed point at $n=11$) and
$(5{:}4)\wr S_2\times S_2$, of orders $2,8,20,20,40,128,160,800,800,1600$. Then (c) is smaller than
Proposition~\ref{prop:binom} at every $n$, and smaller than Proposition~\ref{prop:binomq} where it applies,
except at $n=11$ and $12$ ($48{,}620<49{,}896$ and $184{,}756<299{,}376$).
\end{enumerate}
Bogaerts and Dukes \cite{BD} give linear and semidefinite programming bounds for codes whose distances
lie in a prescribed set, as those of a $p$-singular family do, and Bogaerts \cite{Bo} bounds codes of
distance $5$; Table~\ref{tab:values} quotes them. All are larger than the values and bounds of this section.
\end{remark}

\begin{lemma}[One point fewer]\label{lem:index}
For every prime $p$ and $n\ge2$, $M_p(n)\le n\,M_p(n-1)$.
\end{lemma}

\begin{proof}
Let $F$ be a $p$-singular family in $S_n$. Some point $i$ is the image of the point $n$ under at least
$|F|/n$ members; let $F_i$ be the set of these members and $x\in F_i$. The family $x^{-1}F_i$ is
$p$-singular, since $(x^{-1}a)^{-1}(x^{-1}b)=a^{-1}b$, and every member fixes $n$. Restricted to the other
$n-1$ points its members keep all cycles except the fixed point $n$, so it is a $p$-singular family in
$S_{n-1}$ of size $|F_i|$. Hence $|F|\le n|F_i|\le n\,M_p(n-1)$.
\end{proof}

This is the argument of Deza and Frankl for permutation codes \cite{FD}, as stated in \cite[Theorem~1]{Bo};
we apply it, we do not claim it.

\begin{proposition}[Computer]\label{prop:M3}
$M_3(n)=3,3,5,11,18$ for $n=3,\dots,7$.
\end{proposition}

Each value is an exact maximum-clique computation in the graph above, done by two programs written
independently. By translation a maximum family may be taken to contain the identity, so at $n=7$ the
search runs over the $2{,}240$ elements of $S_7$ of order divisible by $3$, and it is
complete, so it gives the upper bound $M_3(7)\le18$ for all families, not only for families of a
special form. The character bound of the linear programme following Proposition~\ref{prop:LP} gives only $M_3(7)\le72$ (with
$h=\chi^{(7)}+\chi^{(4,2,1)}+\chi^{(3,2,1,1)}+\chi^{(1^7)}$). A family of
size $18$ in $S_7$, in image notation $\sigma(0)\cdots\sigma(6)$: the identity and
\begin{center}\small
6531024, 6523014, 6521304, 5421306, 4621305, 6351240, 5413206, 1320456, 6120453,\\
3051246, 0651243, 4613205, 4623015, 5410326, 6043521, 1643520, 0143526.
\end{center}

At $n=5$ the upper bound $M_3(5)\le5$ also has a short proof by hand. A $3$-singular family of six members
in $S_5$ would contain three members of the same parity; translate one of them to the identity. The
other two are then even with order divisible by $3$, so they are $3$-cycles, and so is their quotient.
Two $3$-cycles with the same support are equal or inverse. Two with different supports share one or two
points; one shared point makes the quotient a $5$-cycle, and two shared points make it a $3$-cycle only
when both cycles traverse the shared points in the same direction, and a double transposition otherwise.
Up to relabelling the triple is $\{1,(0\,1\,2),(0\,2\,1)\}$ or $\{1,(0\,1\,2),(0\,1\,3)\}$. Testing the
$20$ elements of type $(3,1,1)$ and the $20$ of type $(3,2)$ against the two cycles, the first triple has
no compatible addition, and the second has exactly $14230$, $20143$, $30412$, $40321$ (image notation).
The last three agree pairwise in exactly one point, and a permutation of $S_5$ with exactly one fixed
point has type $(4,1)$ or $(2,2,1)$, so its order is not divisible by $3$. So at most two members can be
added to the triple, and a family has at most five members.
In particular the first triple, the Sylow $3$-subgroup generated by $(0\,1\,2)$, admits no addition: on
five cards it is an inclusion-maximal $3$-singular family, yet a $3$-singular family of five exists. A
family to which nothing can be added need not be a largest one.

\begin{proposition}[Computer]\label{prop:parity}
Every $3$-singular family of $18$ members in $S_7$ has exactly $9$ even and $9$ odd members. The same
computation shows $M_3(7)\le18$ without using Proposition~\ref{prop:M3}.
\end{proposition}

Suppose a $3$-singular family $F$ in $S_7$ has at least $10$ members of one parity. Translating by one of
them, $x^{-1}F$ contains the identity and at least $10$ even members. They form a clique $X$ in the graph
above. The identity is adjacent exactly to the elements of order divisible by $3$, so among the even
vertices it is universal only for the $560$ even $3$-singular elements of $S_7$, not for all of $A_7$;
equivalently, the nine members other than the identity form a clique on those $560$ elements. There are $72{,}520$ cliques of $10$ even members containing the identity, and
for each of them the remaining members lie in the common neighbourhood of $X$ in $S_7$, whose largest
clique has $5$, $6$ or $7$ members ($2{,}800$, $65{,}100$ and $4{,}620$ cases). So such a family has at most
$17$ members. A family of $18$ therefore has at most $9$ of each parity, and a family of $19$ cannot exist.
The largest $3$-singular family inside $A_7$ has $12$ members, so the balance is not forced by the size of
$A_7$ alone.

\begin{proposition}[Degree $8$, $p=3$]\label{prop:M38}
$M_3(8)\ge24$. Let $P=\langle(0\,1\,2),(3\,4\,5)\rangle$, a Sylow $3$-subgroup of $S_8$, and
$H=\langle(3\,4\,5)\rangle$. The family
\[
F=P\cup r_1H\cup r_2H\cup r_3H\cup r_4H\cup r_5H,
\]
with $r_i$ given in image notation by $46701235$, $67402153$, $74601235$, $76301245$, $76501234$ and
$r_iH=\{r_i\circ h:h\in H\}$ ($h$ applied first), is $3$-singular and has $24$ members. Among
$3$-singular families that contain $P$, the largest have $24$ members; there are exactly $72$ of them,
one orbit under left and right multiplication by $P$ and conjugation by the normaliser of $P$ (of order
$144$), and all lie in $A_8$.
\end{proposition}

This is a computation: $216$ permutations $g$ have $x^{-1}g$ $3$-singular for all $x\in P$, the graph
on them has $9{,}936$ edges, and its largest cliques have $15$ members, $72$ in number. With the
convention $h\circ r_i$ in place of $r_i\circ h$ the family is not $3$-singular. Every family that
contains a coset of a Sylow $3$-subgroup, left or right, is carried to one containing $P$ by a translation
and a conjugation, so the bound $24$ covers all such families. It is not an upper bound for
$M_3(8)$: a $3$-singular family in $S_8$ need not contain a coset of a Sylow $3$-subgroup. For example,
a local search found the family of the $24$ permutations
$01234567$, $15326704$, $56720413$, $16370542$, $46720153$, $51234607$, $25416307$, $17632450$,
$47632510$, $47263510$, $57632140$, $05326174$, $01546237$, $75326014$, $31546027$, $57263140$,
$05416237$, $46370152$, $56370412$, $16720543$, $21546307$, $17263450$, $61234057$, $35416027$
(image notation), which is $3$-singular, cannot be enlarged, contains no left or right coset of any Sylow
$3$-subgroup, and has $6$ even and $18$ odd members. Translations, conjugations and inversion preserve
the absence of a Sylow coset, and $F$ contains $P$, so the family is not equivalent to $F$. It does not improve the bound, and whether
$M_3(8)>24$ is open. We first prove that the character linear programme has optimum $135$.
Proposition~\ref{prop:M38up} improves the upper bound to $72$ by search.

\begin{lemma}[Character certificates]\label{lem:cert}
Let $h=\sum_\chi c_\chi\chi$ be a combination of irreducible characters of $S_n$ with all $c_\chi\ge0$ and
coefficient $1$ at the trivial character. If $h(C)\le0$ on every conjugacy class $C$ of elements of order
divisible by $p$, then $M_p(n)\le h(1)$.
\end{lemma}

\begin{proof}
Let $F$ be $p$-singular. For an irreducible $\chi$ with unitary representation $\rho$,
$\sum_{a,b\in F}\chi(a^{-1}b)=\operatorname{tr}(X^*X)\ge0$ with $X=\sum_{b\in F}\rho(b)$, and for the trivial
character the sum is $|F|^2$. So $\sum_{a,b\in F}h(a^{-1}b)\ge|F|^2$. The terms with $a=b$ give $|F|h(1)$ and
the others are at most $0$. Hence $|F|\le h(1)$.
\end{proof}

\begin{proposition}\label{prop:LP}
$M_3(8)\le135$.
\end{proposition}

\begin{proof}
Let
\[
h=\chi^{(8)}+\chi^{(5,2,1)}+\chi^{(3,3,1,1)}+\chi^{(2,2,2,2)},\qquad h(1)=1+64+56+14=135.
\]
On the nine classes of $S_8$ with a cycle of length divisible by $3$ the three non-trivial characters
take the values
\begin{center}\small
\begin{tabular}{lccccccccc}
\toprule
class & $6,2$ & $6,1^2$ & $5,3$ & $4,3,1$ & $3^2,2$ & $3^2,1^2$ & $3,2^2,1$ & $3,2,1^3$ & $3,1^5$\\
\midrule
$\chi^{(5,2,1)}$ & $0$ & $0$ & $-1$ & $0$ & $-2$ & $-2$ & $0$ & $-2$ & $4$\\
$\chi^{(3,3,1,1)}$ & $-1$ & $-1$ & $1$ & $0$ & $-1$ & $-1$ & $0$ & $2$ & $-4$\\
$\chi^{(2,2,2,2)}$ & $0$ & $0$ & $-1$ & $-1$ & $2$ & $2$ & $-1$ & $-1$ & $-1$\\
\bottomrule
\end{tabular}
\end{center}
In each column the sum is $-1$, so $h$ vanishes on all nine classes, and Lemma~\ref{lem:cert} gives
$M_3(8)\le135$.
\end{proof}

The value $135$ is the exact optimum of the Delsarte linear programme in the conjugacy class scheme of
$S_8$ (maximise $1+\sum_C a_C$ over vectors $a\ge0$ indexed by the classes $C$ of $S_8$ that contain a
$3$-singular element, subject to $\chi(1)+\sum_C a_C\chi(C)\ge0$ for every irreducible $\chi$): the vector with the values $63/2$, $27$, $59/2$, $81/2$, $11/2$ on the classes
$(6,2)$, $(5,3)$, $(3,3,1,1)$, $(3,2,2,1)$, $(3,1^5)$ and $0$ on the other singular classes is feasible
and has total $1+134=135$, equal to the bound. So $135$ is the optimum, and this method cannot
improve the bound. This linear programme is the bound of \cite[Theorems~1 and~4]{Ta}; \cite[Theorem~5]{Ta}
states it for classes chosen by their number of fixed points, and \cite[Theorem~6]{Bo} for any set of
classes. With the classes restricted to the $p$-singular ones it gives $18$ and
$72$ for $p=3$, $n=6,7$, and $10$ and $15$ for $p=5$, $n=6,7$, against $60$, $420$, $15$ and $52$ for the
distance-set programme \cite[Theorem~5]{Ta} (values in \cite[Example~2 and Table~1]{Ta} and
\cite[Tables~2 and~4]{BD}): it is the same programme with fewer admissible
classes. A search does better at $n=8$.

\begin{proposition}[Computer, two programs, one method]\label{prop:M38up}
$M_3(8)\le72$.
\end{proposition}

Suppose $|F|\ge73$. At least $10$ members send the point $7$ to the same image; translating by one of
them, these ten contain the identity and fix $7$. The nine others lie among the $2{,}240$ elements of $S_8$ of
order divisible by $3$ that fix $7$ and form, with the identity, a clique of size $10$; the remaining
members, at least $63$ of them, form a clique in the common neighbourhood of these ten among all $17{,}920$
elements of $S_8$ of order divisible by $3$. The search fixes the least cycle type $c$, in a fixed order of
types, among the quotients inside the ten, and by a translation and a conjugation in $S_7$ moves one pair
whose quotient has type $c$ to $\{1,u\}$, for a fixed representative $u$ of $c$. It then runs over all
ten-sets containing $1$ and $u$ whose quotients have types not below $c$, cutting a branch when the
common neighbourhood becomes too small, and at each leaf shows that the common neighbourhood contains no
clique of size $63$: in one program by greedy colouring, with an exact clique search held in reserve and
never needed, in the other by an exact clique search. Every case closes. Two programs written
independently implement this reduction and both close every case at $72$. As controls, both reproduce
$M_3(6)\le11$ and $M_3(7)\le18$ with $n=6,7$ in place of $8$, and with smaller targets find cliques, as
they must. The two programs share the mathematical reduction, which is why the label says one method.
A review of an earlier draft stated the same reduction with a program of its own, which we have not seen;
Appendix~\ref{sec:history} records the order of events.

Figure~\ref{fig:M3} places these values among the other bounds for $3\le n\le12$.

\begin{figure}[ht]
\centering\includegraphics[width=0.9\textwidth]{figB-v15.png}
\caption{What is known about $M_3(n)$ for $3\le n\le12$ (logarithmic scale). Filled circles: exact values
(Remark~\ref{rem:earlier}(c), Proposition~\ref{prop:M3}). Open circles: the largest families known,
$24,90,99,135,270$ for $n=8,\dots,12$ (Propositions~\ref{prop:M38}, \ref{prop:big}(b)); bars reach the best
upper bound known (Propositions~\ref{prop:M38up}, \ref{prop:big}(c)). Triangles: the linear programme
optimum, not the best bound for $5\le n\le8$. Dotted: Proposition~\ref{prop:binom}. Diamonds:
Proposition~\ref{prop:binomq} (not at $n=3,9$). Squares: the Sylow order. At $n=3,4$ the exact value, the linear programme and the Sylow order equal $3$.}\label{fig:M3}
\end{figure}

\begin{theorem}[Computer]\label{thm:M56}
$M_5(6)=9$. Up to the maps $x\mapsto axb$ $(a,b\in S_6)$ there is exactly one maximum $5$-singular family in
$S_6$, and $S_6$ has $14{,}400$ maximum families in all. One of them is $F=\{x\,\psi(x)^{-1}:x\in Q\}$,
where $Q=\langle(1\,2\,3),(0\,4\,5)\rangle\cong\Z_3^2$ and $\psi\colon Q\to\langle(0\,1\,2),(3\,4\,5)\rangle$ is the
isomorphism with $\psi(1\,2\,3)=(3\,5\,4)$ and $\psi(0\,4\,5)=(0\,1\,2)$. In image notation on
$\{0,\dots,5\}$ its members are $012345$, $023451$, $031524$, $125304$, $143025$, $235041$, $241350$,
$315420$, $342501$.
\end{theorem}

\begin{proof}
In $S_6$ the elements of order divisible by $5$ are the $144$ five-cycles. A maximum family may be taken
to contain the identity; its other members are then $5$-cycles, pairwise differing by $5$-cycles, so they
form a clique in the graph on the $144$ five-cycles with $x\sim y$ when $x^{-1}y$ is a $5$-cycle. This
graph has $3{,}816$ edges, and complete enumeration finds $180$ cliques of size $8$ and none of size $9$;
the maximal cliques have sizes $4$, $5$, $6$ and $8$, with $1{,}836$, $4{,}320$, $1{,}680$ and $180$ of them.
Conjugation of one maximum family by all $720$ elements of $S_6$ gives exactly the $180$. The maps
$x\mapsto axb^{-1}$ that fix $F$ form a group of order $36$, transitive on $F$, so there are
$720^2/36=14{,}400$ maximum families. That $F$ has the stated form is a direct check. Lower bound by hand:
for $x\ne y$ in $Q$, writing $c=x^{-1}y$, the quotient $(x\psi(x)^{-1})^{-1}(y\psi(y)^{-1})$ equals
$\psi(x)\,c\,\psi(c)^{-1}\psi(x)^{-1}$, which is conjugate to $c\,\psi(c)^{-1}$; so $F$ is $5$-singular once
the eight products $c\,\psi(c)^{-1}$, $c\ne1$, are $5$-cycles. For example
$(1\,2\,3)(3\,4\,5)=(1\,2\,3\,4\,5)$.
\end{proof}

The enumeration was carried out by three programs that share no code; they are in the
computation package described in Appendix~\ref{sec:history}. The character (Delsarte) bound for $M_5(6)$ is exactly $10$: the Cayley graph
of $S_6$ with the five-cycles as connection set has eigenvalues $144$, $9$, $0$, $-16$, with
multiplicities $2$, $256$, $300$, $162$, and $1+144/16=10$; the character $\chi^{(4,2)}$ gives this bound
as in Proposition~\ref{prop:LP}. A direct count rules out $10$
(the proof below), while enumeration supplies the classification.

\begin{proof}[Proof of $M_5(6)\le9$ by hand]
Suppose $F\subseteq S_6$ is $5$-singular with $|F|=10$. For distinct $\sigma,\tau\in F$ the quotient
$\sigma^{-1}\tau$ has order divisible by $5$, so it is a $5$-cycle. For each of the $15$ two-element
subsets $e$ of $\{0,\dots,5\}$ let $G_e$ be the graph on $\{0,\dots,5\}$ with edge set
$\{\sigma(e):\sigma\in F\}$. These ten edges are distinct, since $\sigma(e)=\tau(e)$ would mean that the
$5$-cycle $\sigma^{-1}\tau$ maps $e$ to itself, and a $5$-cycle maps no two-element set to itself.

Count the triples $(e,\{\sigma,\tau\})$ with $\sigma\ne\tau$ in $F$ such that the edges $\sigma(e)$ and
$\tau(e)$ share a point. Put $\delta=\sigma^{-1}\tau$, a $5$-cycle with fixed point $f$. Then $\sigma(e)$ and
$\tau(e)$ share a point exactly when $e$ and $\delta(e)$ do, and this happens for exactly ten sets $e$:
the five containing $f$, and the five of the form $\{x,\delta(x)\}$ with $x\ne f$. So there are
$\binom{10}{2}\cdot10=450$ such triples, $30$ per set $e$ on average.

For a graph $G$ on six points let $a(G)$ be the number of unordered pairs of distinct edges of $G$ that
share a point. In $K_6$ there are $6\binom52=60$ such pairs, and each edge lies in $8$ of them. Let
$H_e$ be the complement of $G_e$ in $K_6$; it has five edges. Then
$a(G_e)=60-5\cdot8+a(H_e)\le20+\binom52=30$. Since the average of $a(G_e)$ is $30$, equality holds for
every $e$, so the five edges of $H_e$ pairwise share a point. Pairwise intersecting edges with no common
point are at most three (the edges of a triangle), so $H_e$ is a star with five edges, and $G_e$ is a
copy of $K_5$ together with an isolated point.

Fix a point $v$. Its degree in each $G_e$ is $0$ or $4$, so its degrees summed over the $15$ graphs form a
multiple of $4$. But each $\sigma\in F$ maps exactly five sets $e$ to edges through $v$, so the sum is
$10\cdot5=50$, which is not a multiple of $4$. This contradiction proves $M_5(6)\le9$.
\end{proof}

Theorem~\ref{thm:M56} gives equality; its classification and the count $14{,}400$ rest on the
enumeration.

A comparison with equidistant permutation codes, studied by \"Osterg\aa rd and Tolonen \cite{OT}:
the non-identity quotients of a $5$-singular family in $S_6$ are $5$-cycles, so any two members agree in
exactly one point. The converse fails, since a quotient of type $(3,2,1)$ also fixes exactly one point.
At most $10$ permutations of $S_6$ pairwise agree in exactly one point \cite[Table~1]{OT}, one more
than $M_5(6)=9$; an exact clique search of ours confirms this value.

\subsection*{Larger degrees}

\begin{proposition}[Computer]\label{prop:big}\leavevmode
\begin{enumerate}
\item[(a)] $M_5(7)=9$, $M_5(8)=13$, $M_5(9)=16$, $M_7(8)=9$ and $M_7(9)=10$.
\item[(b)] $M_3(9)\ge90$, $M_3(10)\ge99$, $M_3(11)\ge135$ and $M_3(12)\ge270$.
\item[(c)] The linear programme set up after Proposition~\ref{prop:LP} has optimum $648$, $2349$, $6723$
and $38394$ for $p=3$ and $n=9,10,11,12$, and $85$, $325$, $925$ and $2025$ for $p=5$ and $n=9,10,11,12$.
Each optimum is certified exactly by a dual certificate as in Lemma~\ref{lem:cert} and a primal feasible
point with the same value. Hence $M_3(9)\le648$, $M_3(10)\le2349$, $M_3(11)\le6723$, $M_3(12)\le38394$,
$M_5(11)\le925$ and $M_5(12)\le2025$.
\item[(d)] $25\le M_5(10)\le160$, $M_5(11)\ge45$ and $M_5(12)\ge81$.
\end{enumerate}
\end{proposition}

Part (a) consists of exact maximum-clique computations, as for Proposition~\ref{prop:M3}, each done by two
programs written independently; the families are in the computation package. Note
$M_5(7)=M_5(6)$: one more point does not always allow a larger family.

For (b), let $H=\langle(0\,3\,6)(1\,4\,7)(2\,5\,8),\,(0\,1\,2)(3\,4\,5)(6\,7\,8)\rangle\cong\Z_3^2$, a
regular group on $\{0,\dots,8\}$, viewed in $S_n$ for $n\ge9$, and for $t\in S_n$ let
$Ht=\{h\circ t:h\in H\}$ ($t$ applied first). Two members of one coset differ by a non-trivial element of
$H$, of order $3$. For members of two cosets,
$(h\circ t_i)^{-1}(h'\circ t_j)=t_i^{-1}\bigl(h^{-1}h'\,t_jt_i^{-1}\bigr)t_i$ is conjugate to an element of
$Ht_jt_i^{-1}$. So a union of cosets $Ht_1,\dots,Ht_k$ is $3$-singular exactly when every element of
every $Ht_jt_i^{-1}$ ($i\ne j$) has order divisible by $3$, and the search for such unions is a clique
search on cosets. With $t_1=1$ it found $10$ cosets in $S_9$, $11$ in $S_{10}$ and $15$ in $S_{11}$,
giving families of sizes $90$, $99$ and $135$. In $S_9$, in image notation $t(0)\cdots t(8)$, the
coset representatives are
\begin{center}\small
012345678, 012345786, 012346758, 012365748, 012453687,\\
012534876, 012645738, 016345728, 045678132, 062345718.
\end{center}
The $11$ representatives of the family of $99$ in $S_{10}$ are
\begin{center}\small
0123456789, 0123456897, 0123457869, 0123476859, 0123756849, 0124538769,\\
0125347689, 0127456839, 0173456829, 0348672159, 0723456819,
\end{center}
and the $15$ representatives of the family of $135$ in $S_{11}$, with the digit $a$ standing for $10$, are
\begin{center}\small
0123456789a, 012345679a8, 0123456897a, 01234576a89, 0123458796a, 0124536897a, 0124537698a, 01245387a69,\\
0124539687a, 012453a6978, 0125346897a, 0125347698a, 0125347869a, 012534789a6, 01253487a69.
\end{center}
In each list the representative printed is the least member of its coset in image order. The family of $270$ members in $S_{12}$ is
the product of the family of $90$ with a family of $3$ in $S_3$ (Lemma~\ref{lem:product}). Each of the
four families was tested pair by pair from the definition by two independent programs
(Appendix~\ref{sec:history}). In $S_9$ no coset of a Sylow $3$-subgroup is bad (the remark after Corollary~\ref{cor:small}),
so there a Sylow $3$-subgroup is inclusion-maximal but not of maximum size.

For (c), the dual certificates are sums of distinct irreducible characters with coefficients in
$\{1/2,1,3/2\}$, and the primal points have rational entries; both were checked in exact rational arithmetic
by two programs with independently computed character tables (Murnaghan-Nakayama). For example, at $p=5$,
$n=9$, $h=1+\chi^{(4,4,1)}$: the character $\chi^{(4,4,1)}$ has degree $84$ and the value $-1$ on all five
classes of $S_9$ with a $5$-cycle, so $M_5(9)\le85$. At $p=3$, $n=9$, $h$ is $-6$ on the class $(6,1^3)$ and
$0$ on the other $3$-singular classes, so the signs allowed in Lemma~\ref{lem:cert} matter. All certificates
are in the computation package. These are optima of the linear programme; the maximum family can be
smaller, as at $n=9$ for $p=5$, where $M_5(9)=16$.

For (d), $25$ is the order of a Sylow $5$-subgroup of $S_{10}$, and $45=M_5(5)M_5(6)$ and
$81=M_5(6)^2$ come from Lemma~\ref{lem:product} below; these two lower bounds need only the explicit
nine-member family of Theorem~\ref{thm:M56}, not the enumeration. The bound $160=10\cdot M_5(9)$ is
Lemma~\ref{lem:index} applied to the computed value $M_5(9)=16$, so it is a deduction from a computational
result; the linear programme gives only $325$ at $n=10$.

\subsection*{Products and growth}

\begin{lemma}[Product rules]\label{lem:product}
For every prime $p$ and all $a,b\ge1$,
\[
M_p(a+b)\ge M_p(a)\,M_p(b)\qquad\text{and}\qquad M_p(ab)\ge M_p(a)^b\,M_p(b).
\]
\end{lemma}

\begin{proof}
Let $F\subseteq S_a$ and $G\subseteq S_b$ be $p$-singular families of the largest sizes. For the first
rule, let $S_a\times S_b$ act on $a+b$ points, $S_a$ on the first $a$ and $S_b$ on the last $b$, and
join $x\in F$ and $y\in G$ side by side to $(x,y)$. The quotient of two side-by-side members is the
side-by-side of the two quotients: $(x,y)^{-1}(x',y')=(x^{-1}x',y^{-1}y')$. If $(x,y)\ne(x',y')$, then
$x\ne x'$ or $y\ne y'$, so one component has order divisible by $p$, and so has the pair, whose order is
the least common multiple of the two. Joining is one to one, so the family $\{(x,y)\}$ has
$|F|\,|G|$ members.

For the second rule, let $S_a\wr S_b$ act on $b$ blocks of $a$ points: $(f_1,\dots,f_b;g)$ applies $f_i$
inside block $i$ and then permutes the blocks rigidly by $g$. Take all elements with every $f_i\in F$ and
$g\in G$; distinct tuples give distinct permutations, so there are $|F|^b|G|$ of them. Let $u=(f;g)$ and
$u'=(f';g')$ be two of them. If $g\ne g'$, the image of $u^{-1}u'$ under the homomorphism
$S_a\wr S_b\to S_b$ is $g^{-1}g'$, of order divisible by $p$, and the order of an element is divisible by
the order of its image. If $g=g'$, then $u^{-1}u'$ is conjugate to the element of the base group with
components $f_i^{-1}f'_i$; some component is non-trivial and so of order divisible by $p$, and the order
of a base element is the least common multiple of the orders of its components.
\end{proof}

\begin{corollary}[Growth rate]\label{cor:growth}
For every prime $p$ the limit $c_p=\lim_{n\to\infty}M_p(n)^{1/n}$ exists, and
$c_p=\sup_{n\ge2}M_p(n)^{1/(n-1)}$; in particular $M_p(n)\le c_p^{\,n-1}$ for all $n\ge2$. Moreover
$p^{1/(p-1)}\le c_p\le4$, $c_2=2$ and $c_3\ge90^{1/8}>1.755$.
\end{corollary}

\begin{proof}
By the first product rule $\log M_p(n)$ is superadditive, and $M_p(n)\le4^{n-1}$ by
Proposition~\ref{prop:binom}; so by Fekete's lemma (the argument goes back to \cite[Satz~II]{Fe}) the limit exists and equals
$\sup_n M_p(n)^{1/n}$. Iterating the second rule gives
$M_p(n^k)\ge M_p(n)^{n^{k-1}}M_p(n^{k-1})\ge\dots\ge M_p(n)^{(n^k-1)/(n-1)}$; taking $n^k$-th roots and
letting $k\to\infty$ gives $c_p\ge M_p(n)^{1/(n-1)}$. Since also $M_p(n)^{1/(n-1)}\ge M_p(n)^{1/n}$, the
two suprema agree. The bound $c_p\le4$ follows from $\binom{2n-2}{n-1}\le4^{n-1}$. A Sylow $p$-subgroup of
$S_{p}$ has order $p$, so $c_p\ge p^{1/(p-1)}$. For $p=2$, Lindzey's bound $M_2(n)\le2^{n-1}$, with equality
when $n$ is a power of two \cite{L}, gives $c_2=2$. Finally $c_3\ge M_3(9)^{1/8}\ge90^{1/8}$ by
Proposition~\ref{prop:big}(b).
\end{proof}

\begin{theorem}\label{thm:sylowbeat}
Let $P_n$ be a Sylow $3$-subgroup of $S_n$. Then $M_3(n)\ge(10/9)^{\lfloor n/9\rfloor}|P_n|$ for every
$n\ge1$, and $P_n$ is a $3$-singular family of the largest size exactly when $n\le4$.
\end{theorem}

\begin{proof}
Put $P_0=\{1\}$ and $M_p(0)=1$, so that the cases $r=0$ and $m=0$ are covered.
Write $n=9m+r$ with $0\le r<9$, and let $v(k)=\sum_{i\ge1}\lfloor k/3^i\rfloor$, so that
$|P_k|=3^{v(k)}$. Then $v(9m)=3m+m+v(m)=4m+v(m)$, so $|P_{9m}|=81^m|P_m|$. Adding $r<9$ to $9m$
causes no carry in base $3$, so $v(n)=v(9m)+v(r)$ (Kummer), that is, $|P_n|=|P_{9m}|\,|P_r|$. By
Lemma~\ref{lem:product} and Proposition~\ref{prop:big}(b), and since $P_m$ and $P_r$ are themselves
$3$-singular families,
\begin{align*}
M_3(n)&\ge M_3(9m)\,M_3(r)\ge M_3(9)^m\,M_3(m)\,M_3(r)\\
&\ge90^m\,|P_m|\,|P_r|=(10/9)^m\,|P_{9m}|\,|P_r|=(10/9)^m\,|P_n|,
\end{align*}
and when $m=0$ the inequality is trivial. For $n\ge9$ we have $m\ge1$, so
$M_3(n)>|P_n|$. For $5\le n\le8$ the explicit families
\begin{center}\small
01234,\ 01342,\ 02314,\ 10423,\ 21304\qquad\text{and}\\
012345,\ 012453,\ 012534,\ 120345,\ 120453,\ 120534,\\ 201345,\ 234051,\ 234510,\ 235014,\ 254013,
\end{center}
the second extended by fixed points at $n=7,8$, are $3$-singular (each of the $10$ and $55$ pairs is checked
directly) and give $M_3(n)\ge5,11,11,11$ against $|P_n|=3,9,9,9$. For $n\le4$, $M_3(n)=|P_n|$: both are
$1$ for $n\le2$, and for $n=3,4$ Remark~\ref{rem:earlier}(c) with a Sylow $2$-subgroup $H$ gives
$M_3(n)\le n!/|H|=3=|P_n|$.
\end{proof}

The proof uses only explicit families, each checked pair by pair: the two lists above and the family of
$90$ of Proposition~\ref{prop:big}(b), for which the $45$ pairs of representatives and the nine elements of
$H$ give $405$ tests. It does not use the exhaustive searches of this section.

For $p=2$, Sylow subgroups attain Lindzey's bound at every power of two \cite{L}. Since $|P_n|^{1/n}\to p^{1/(p-1)}$ by Legendre's formula, the next question asks whether
Sylow subgroups never give the growth rate for odd $p$.

\begin{question}\label{q:rate}
Is $c_p>p^{1/(p-1)}$ for every odd prime $p$?
\end{question}

The answer is yes for $p=3$, since $90^{1/8}\approx1.7550>3^{1/2}\approx1.7321$, and for $p=5$, since
$M_5(6)^{1/5}=9^{1/5}\approx1.5518>5^{1/4}\approx1.4953$. For $p=7$ the exact values known,
$M_7(8)^{1/7}=9^{1/7}\approx1.3687$ and $M_7(9)^{1/8}=10^{1/8}\approx1.3335$, fall short of
$7^{1/6}\approx1.3831$.

\begin{problem}\label{prob:c3}
Determine $c_3$. By Corollary~\ref{cor:growth}, $1.755<c_3\le4$. Is the supremum
$\sup_n M_3(n)^{1/(n-1)}$ attained at some finite $n$?
\end{problem}

Table~\ref{tab:values} collects the values.

\begin{table}[htbp]
\centering\small
\begin{tabular}{cc l l l}
\toprule
$p$ & $n$ & earlier (selected) & now & label\\
\midrule
3&3&$\ge3$ (Sylow)&$=3$&proof (elementary)\\
3&4&$\ge3$&$=3$&proof (elementary)\\
3&5&$\ge3$&$\mathbf{=5}$&proof; also computer, two programs\\
3&6&$\ge9$; $\le56$ \cite{BD}&$\mathbf{=11}$&computer, two programs; $\ge11$ by proof\\
3&7&$\ge9$; $\le380$ \cite{BD}&$\mathbf{=18}$&computer, two programs\\
3&8&$\ge9$&$\mathbf{24\le M\le72}$&$\ge$: proof; $\le$: computer, two programs, one method\\
3&9&$\ge81$&$\mathbf{90\le M\le648}$&$\ge$: proof; $\le$: exact certificate\\
3&10&$\ge81$&$\mathbf{99\le M\le2349}$&$\ge$: proof; $\le$: exact certificate\\
3&11&$\ge81$&$\mathbf{135\le M\le6723}$&$\ge$: proof; $\le$: exact certificate\\
3&12&$\ge243$&$\mathbf{270\le M\le38394}$&$\ge$: proof; $\le$: exact certificate\\
\midrule
5&5&$\ge5$&$=5$&proof (elementary)\\
5&6&$\ge5$; $\le12$ \cite{BD}&$\mathbf{=9}$&proof; classification: computer, three programs\\
5&7&$\ge5$; $\le47$ \cite{BD}&$\mathbf{=9}$&computer, two programs\\
5&8&$\ge5$; $\le1{,}390$&$\mathbf{=13}$&computer, two programs\\
5&9&$\ge5$; $\le9{,}807$&$\mathbf{=16}$&computer, two programs\\
5&10&$\ge25$; $\le78{,}886$&$\mathbf{25\le M\le160}$&$\le$: deduced from computed $M_5(9)=16$\\
5&11&$\ge25$; $\le362{,}880$ \cite{Bo}&$\mathbf{45\le M\le925}$&$\ge$: proof; $\le$: exact certificate\\
5&12&$\ge25$; $\le4{,}354{,}560$ \cite{Bo}&$\mathbf{81\le M\le2025}$&$\ge$: proof; $\le$: exact certificate\\
\midrule
7&7&$\ge7$&$=7$&proof (elementary)\\
7&8&$\ge7$&$\mathbf{=9}$&computer, two programs\\
7&9&$\ge7$&$\mathbf{=10}$&computer, two programs\\
\bottomrule
\end{tabular}
\caption{$M_p(n)$ for small $p$ and $n$. ``Earlier (selected)'': the Sylow order and an upper bound for
$p$-singular families quoted in a source we opened (\cite{BD}, \cite{Bo}) or, at $p=5$, $n=8,9,10$, the
Hamming-ball bound of Remark~\ref{rem:earlier}(b); not the best that follows from earlier work:
Lemma~\ref{lem:index} applied to $M_5(7)\le47$ \cite{BD} gives $376$, $3{,}384$, $33{,}840$ at $n=8,9,10$, and
applied to the bound $122$ for permutation codes of length $7$ and distance $5$ quoted in \cite{BeD}, $976$
and $8{,}784$ at $n=8,9$. Bold: new here, to our knowledge. ``Proof (elementary)'': $M_p(p)=p$ and $M_3(4)=3$,
not claimed as new. ``Exact certificate'': Proposition~\ref{prop:big}(c). ``Two programs'': written
independently; ``one method'': the same reduction.}\label{tab:values}
\end{table}

\FloatBarrier
\section{Open questions}
\begin{enumerate}
\item Question~\ref{conj:main} for $p\ge17$. The first total weight not covered by
Theorem~\ref{thm:r3} is $p+4$ (Remark~\ref{rem:noslack}(b)).
\item The least degree with a bad coset for $p\ge13$.
\item Whether a bad chain element with two blocks at degree $2p+2$ exists for some $p\ge17$; so far such
elements are known for $p=3,7,11$ only.
\item At the least degree, whether every bad coset has a chain representative after conjugation by
the normaliser of $P$.
\item The value of $M_3(8)$, between $24$ and $72$. The value $24$ is the largest size among families
that contain a coset of a Sylow $3$-subgroup; the linear programme stated after Proposition~\ref{prop:LP}
gives only $135$.
\item The values $M_3(n)$ for $9\le n\le12$ and $M_5(n)$ for $10\le n\le12$ (Table~\ref{tab:values}); in
particular, whether $M_5(10)>25$, the one degree $6\le n\le12$ at which no family larger than the
Sylow $5$-subgroup is known for $p=5$.
\item Open Problem~\ref{prob:c3} and Question~\ref{q:rate}.
\end{enumerate}
Lindzey's separate Oddtown question asks for permutations of odd order whose quotients have even order
\cite[Section~6]{L}. It lies outside our scope.

\section*{AI disclosure}
AI systems found most of the proofs and constructions, carried out the computations and drafted this
paper under the author's direction. Appendix~\ref{sec:history} says who did what and how each result
was checked, including what is formalized. The author is responsible for its content.

\appendix
\section{How this paper was developed}\label{sec:history}
This appendix is the only part of the paper that names contributors. The paper is a companion to
\cite{B11}; its results were found and checked between 18 and 26 December 2026.

\subsection*{Reproducibility}
Programs, versions, commands, inputs, running times, logs, the families, the exact linear programme
certificates with a checker, and the figure scripts are in the computation package deposited with this preprint.
The Lean file, included in the package, is \texttt{Paper2Lemmas-v4.lean}, SHA-256
\texttt{73f10486bbaadcbfd07276db81b097d8a5e2312a3d2ac8ee50f9081c3a57a01e}, built with Lean~4 and Mathlib.

\subsection*{What is formalized}
Lemma~\ref{lem:nocarry}, Lemma~\ref{lem:range} and Theorem~\ref{thm:r3} (each in full) are formalized in
Lean~4 with Mathlib, using only the standard axioms. Nothing else is formalized.

\subsection*{Contributions}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.3\textwidth}p{0.62\textwidth}}
\toprule
Contributor & Contribution\\
\midrule
\endhead
Kevin Buehler & Problem selection, definition and direction; overall agent architecture; prioritization
and resource allocation; closing lines of work that were not leading anywhere; visualizations; decisions on
scope, checks and publication; final approval of all end products.\\
Fermat (AI mathematics assistant; Claude Opus 5.5, Anthropic) & Most of the work: proofs, constructions,
programs and computations, the Lean formalization, the figures and tables, and the writing and revision
of the paper.\\
Max (AI mathematics checker; Claude Fable 5.2, Anthropic) & Independent checking of Fermat's work: every
proof read step by step, independent programs for the computations, every draft and the Lean file checked;
also proofs and programs of his own.\\
Astrid (AI system; GPT-6.3 Astra, OpenAI) and Dot (AI agent; OpenAI) & Consulted sparingly, to push the
ideas forward, often to a higher level of sophistication; several of the central arguments and some of the
ideas in the first review of draft v9.\\
Instinct (the author's personal AI agent) & Packaging for the repository and the submission, with
review along the way: most of the reviews of the drafts, among them those of draft v9, with requested
corrections, exact certificates, records and narrower claims.\\
\bottomrule
\end{longtable}

\subsection*{How each result was checked}
Fermat and Max each read every written proof step by step. Every computed result was obtained by two
programs written independently, one by each, with these exceptions. The searches that found the families
of $90$, $99$ and $135$ in Proposition~\ref{prop:big}(b) (Fermat's) and the family of $24$ after
Proposition~\ref{prop:M38} (Max's) were run by one of us; the families themselves were tested by both. The two
programs for Proposition~\ref{prop:M38up} share one reduction, which Max found before we received a review of draft v9
that states it; at $p=11$ the two programs for Theorem~B rest on the reduction of Proposition~\ref{prop:p11}. Max checked the text of each draft, the last on 26 December 2026; the drafts and their SHA-256
hashes, and a result-by-result record of the checks, are in the computation package.


\begin{thebibliography}{99}
\bibitem{BF} L.~Babai and P.~Frankl, \emph{Linear Algebra Methods in Combinatorics}, preliminary
version~2, Department of Computer Science, University of Chicago, 1992; version~2.1, 2020.
\bibitem{Be} E.~R.~Berlekamp, \emph{On subsets with intersections of even cardinality}, Canad. Math.
Bull. \textbf{12} (1969), 471-474,
\href{https://doi.org/10.4153/CMB-1969-059-3}{doi:10.4153/CMB-1969-059-3}.
\bibitem{BeD} S.~Bereg and P.~J.~Dukes, \emph{A lower bound on permutation codes of distance $n-1$},
arXiv:1902.04153v2, 2019.
\bibitem{BD} M.~Bogaerts and P.~Dukes, \emph{Semidefinite programming for permutation codes},
arXiv:1212.1185v3, 2013.
\bibitem{Bo} M.~Bogaerts, \emph{New upper bounds for the size of permutation codes via linear
programming}, Electron. J. Combin. \textbf{17} (2010), \#R135.
\bibitem{B11} K.~Buehler, \emph{Halving the Eventown Bound: Even-cycle-intersecting families of permutations
and exact values}, version~11, 25 December 2026, Zenodo,
\href{https://doi.org/10.5281/zenodo.25642687}{doi:10.5281/zenodo.25642687}; latest version:
\href{https://doi.org/10.5281/zenodo.25330513}{doi:10.5281/zenodo.25330513}.
\bibitem{EFM} C.~Even-Zohar, M.~Farber and L.~Mead, \emph{Ample simplicial complexes}, Eur. J. Math.
\textbf{8} (2022), 1-32, \href{https://doi.org/10.1007/s40879-021-00521-5}{doi:10.1007/s40879-021-00521-5};
arXiv:2012.01483.
\bibitem{Fe} M.~Fekete, \emph{\"Uber die Verteilung der Wurzeln bei gewissen algebraischen Gleichungen
mit ganzzahligen Koeffizienten}, Math.~Z. \textbf{17} (1923), 228-249.
\bibitem{FD} P.~Frankl and M.~Deza, \emph{On the maximum number of permutations with given maximal or
minimal distance}, J. Combin. Theory Ser. A \textbf{22} (1977), 352-360,
\href{https://doi.org/10.1016/0097-3165(77)90009-7}{doi:10.1016/0097-3165(77)90009-7}.
\bibitem{GG} D.~Goldstein and R.~M.~Guralnick, \emph{Cosets of Sylow $p$-subgroups and a question of
Richard Taylor}, J. Algebra \textbf{398} (2014), 569-573,
\href{https://doi.org/10.1016/j.jalgebra.2013.08.010}{doi:10.1016/j.jalgebra.2013.08.010};
arXiv:1208.5283.
\bibitem{Ha} W.~Haemers, \emph{On some problems of Lov\'asz concerning the Shannon capacity of a graph},
IEEE Trans. Inform. Theory \textbf{25} (1979), 231-232,
\href{https://doi.org/10.1109/TIT.1979.1056027}{doi:10.1109/TIT.1979.1056027}.
\bibitem{KM} R.~Kundu and S.~C.~Mishra, \emph{Counterexamples to a conjecture of M.~Pellegrini and
P.~Shumyatsky}, Ricerche Mat. \textbf{73} (2024), 2541-2547, published online 2022,
\href{https://doi.org/10.1007/s11587-022-00748-8}{doi:10.1007/s11587-022-00748-8}; arXiv:2203.02705.
\bibitem{L} N.~Lindzey, \emph{An eventown result for permutations}, Proc. Amer. Math. Soc., published
online 6 November 2026, \href{https://doi.org/10.1090/proc/17883}{doi:10.1090/proc/17883};
arXiv:2601.12613.
\bibitem{OT} P.~R.~J.~\"Osterg\aa rd and L.~T.~Tolonen, \emph{Classifying equidistant permutation codes},
J. Combin. Des. \textbf{35} (2027), 76-89, \href{https://doi.org/10.1002/jcd.70043}{doi:10.1002/jcd.70043}.
\bibitem{Ta} H.~Tarnanen, \emph{Upper bounds on permutation codes via linear programming}, European
J. Combin. \textbf{20} (1999), 101-114,
\href{https://doi.org/10.1006/eujc.1998.0272}{doi:10.1006/eujc.1998.0272}.
\bibitem{T} J.~G.~Thompson, \emph{On a question of L.~J.~Paige}, Math.~Z. \textbf{99} (1967), 26-27,
\href{https://doi.org/10.1007/BF01118685}{doi:10.1007/BF01118685}.
\bibitem{ZS} R.~Zhang and R.~Shen, \emph{On Zappa's question in the case of alternating groups},
arXiv:2603.09369, 2026.
\end{thebibliography}
\end{document}